\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Spine Geometry of Partition Lattices: CAT(0) Obstructions, Curvature Anisotropy and AMLE Approximations},pdfauthor={Giovanni Rossi},pdfsubject={Extended mathematical preprint},pdfkeywords={partition lattice, atomic multilinear extension, CAT(0), curvature, least-squares approximation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\U}{\mathcal U_n}
\newcommand{\one}{\mathbf 1}
\newcommand{\CAT}{\operatorname{CAT}}
\newcommand{\Pill}{\operatorname{Pill}}
\newcommand{\AMLE}{\operatorname{AMLE}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\HS}{\mathrm{HS}}
\title{Spine Geometry of Partition Lattices: CAT(0) Obstructions, Curvature Anisotropy and AMLE Approximations}
\author{Giovanni Rossi\thanks{Artificial intelligence
has assisted this research in the role of a mathematical
interlocutor. All mathematical proofs are analytical.
The supplementary software and computational data serve
exclusively illustrative and reproducibility purposes.}\\
Independent researcher\thanks{\texttt{roxyjean@gmail.com};
ORCID 0000-0001-5215-4325}}
\date{\today}
\begin{document}
\maketitle
\begin{abstract}
We study the atomic multilinear extension (AMLE) of a function on a finite atomistic lattice, and develop the intrinsic and extrinsic geometry arising from the pair coordinates of the partition lattice. On the minimum-transitive realization, the squared length of a merge of blocks of sizes $a,b$ is $ab$. Its intrinsic Euclidean length space is CAT(0) precisely for at most three labels. The four-label normal link of the diagonal has spherical systole $2\arccos\sqrt{2/5}+4\arccos(1/\sqrt5)$ and twelve minimizing circuits in a single relabelling orbit. At regular intersections with the constant-coordinate diagonal (the spine), invariant AMLE level hypersurfaces have at most two transverse principal curvatures, explicitly determined by atomic-size and triple-count polynomials. We characterize the second-order information rank and umbilic mixtures, and identify higher-order spine jets with rank-truncated partition zeta data and weighted-degree block moments. We then develop two least-squares approximation hierarchies, based respectively on atomic degree and lattice rank. Their separation is measured by atomic join redundancy. A join Gram matrix expressed in Bell numbers yields explicit affine approximations, a residual kernel for the two order-two problems, and closed scalar formulas under relabelling invariance. For $n\ge4$ no universal interior spine point preserves gradients under uniform-partition affine projection, even for invariant AMLEs; a curvature stability estimate relates vertex approximation to regular spine geometry. An exact six-label matching example distinguishes coefficient truncation, restricted projection and unrestricted projection. A reproducible computational illustration extends this example to even label counts through 24 and approximation orders through four. All theorems have analytical proofs.
\end{abstract}


\section{Introduction}
A partition of a finite label set can be represented either by its blocks or by the unordered pairs lying within a common block. The latter representation embeds the refinement lattice in a Boolean cube without turning it into a Boolean lattice. This elementary distinction leads to three related questions. First, what is the intrinsic length geometry of a continuous realization which retains transitivity? Second, how can arbitrary functions on the partition lattice be extended to the pair-coordinate space so that their differential properties reflect the original lattice? Third, how should these extensions be approximated when polynomial degree and lattice rank measure different kinds of complexity?

We address the second question by assigning a distinguished square-free monomial to every partition, with coefficients obtained by M\"obius inversion on the partition lattice itself. We call the resulting polynomial the \emph{atomic multilinear extension} (AMLE). Unlike classical Boolean multilinear interpolation \cite{Owen}, the AMLE prescribes interpolation at the closed atomic supports rather than at all Boolean vertices. It is the unique interpolant in their monomial span. This construction also applies to an arbitrary finite atomistic lattice. The author's recent study of random graphs \cite{Random} uses the classical Boolean setting on the same pair-coordinate ground set; the present construction uses a different domain of inversion and generally gives a different polynomial.

The diagonal joining the finest and coarsest partition vectors is the common object in the two geometric questions. We call this particular diagonal the \emph{SPINE}. In the minimum-transitive region it lies in every maximal chain simplex. In the classical clique partitioning polytope its open segment is interior, and for a relabelling-invariant AMLE it is the symmetry axis of the gradient. These two roles must be distinguished: the intrinsic curvature obstruction of the singular complex is not the extrinsic curvature of a smooth level hypersurface in the ambient space.

The minimum-transitive space is closely related to classical ultrametric fans and the Bergman complex of the complete graphical matroid \cite{AK,FS}. The combinatorial identification is not a new one. Our interest is in the particular intrinsic Euclidean length metric inherited from pair coordinates, which differs from rank orthoschemes \cite{BM,Hirai} and tree-edge metrics \cite{BHV,GD,Lin}. We compute the spherical systole of the four-label Bergman link in Euclidean pair coordinates, identify the twelve minimizing circuits, and deduce the sharp CAT(0) cutoff for the bounded labelled realization. Companion product and {\L}ukasiewicz realizations illustrate how changes of metric alter the conclusion.

For the extrinsic geometry, symmetry reduces the Hessian to the two nontrivial classes of the Johnson scheme on unordered pairs. The resulting curvature formula is particularly informative because the two coefficients reduce to atomic-size and triple-count polynomials. This makes it possible to vary anisotropy while leaving the entire spine restriction unchanged. Higher jets then lead to a finite-dimensional reconstruction problem, and to an equivalent formulation in terms of block moments.

The third question is motivated by the least-squares theory of pseudo-Boolean functions developed by Hammer and Holzman \cite{HH}. The AMLE permits two distinct approximation hierarchies: one restricts the degree of the polynomial, and the other restricts the rank of the generating partition. The difference between these statistics is the number of redundant atoms in its full support. The two hierarchies coincide on matching-supported coefficient truncations, but their unrestricted orthogonal projections need not coincide even for such a target. The join structure provides a Bell-number Gram matrix, from which we obtain exact approximation formulas. The failure of universal first-derivative preservation at any open spine point for $n\ge4$, even under relabelling invariance, and an explicit connection with curvature clarify the differences between Boolean and partition-lattice approximation.

We use classical incidence algebra, elementary Euclidean geometry and standard metric comparison theorems. Our contributions are the specific constructions and calculations developed below, rather than the general theories on which they rely. No claim of historical priority for the general atomistic extension or the established geometric machinery is made.

Sections 2--5 develop the atomic representation and intrinsic geometry; Sections 6--8 examine curvature and differential reconstruction; Section 9 treats approximation, and Section 10 concludes. Appendix A combines an exact hand-worked example with a larger orbit-reduced numerical illustration.

All mathematical results in this paper are established analytically. The computational material accompanying the appendix serves exclusively to illustrate the approximation theory and its geometric consequences. No proof depends on computational verification or on the supplementary software and data.

\section{Atomic coordinates and the AMLE}
\subsection{The partition lattice}
Let $[n]=\{1,\ldots,n\}$, let $E_n=\binom{[n]}2$ and let $N=|E_n|$. Denote by $\Pi_n$ the lattice of partitions ordered by refinement. Its bottom $\bot$ is the finest partition and its top $\top$ has one block. The atoms are identified with pairs in $E_n$. Put
\[
 A(P)=\{\{i,j\}\in E_n:i,j\text{ belong to one block of }P\},\qquad x(P)=\one_{A(P)}.
\]
Write $s(P)=|A(P)|$ and $r(P)=n-|P|$ for atomic size and lattice rank, respectively. Then $P\le Q$ if and only if $A(P)\subseteq A(Q)$, and
\[
 s(P)=\sum_{B\in P}\binom{|B|}{2}.
\]
For $n\ge2$ the spine is the segment
\[
 \mathcal S_n=\{t\one:0\le t\le1\}\subseteq\mathbb R^{E_n}.
\]
The case $n=1$ has a single point; statements about regular hypersurfaces will be restricted to $n\ge3$.

We use the falling and rising factorial powers, following Graham, Knuth and Patashnik \cite[Section 2.6]{GKP}, with the convention
\[
 t^{\underline j}=t(t-1)\cdots(t-j+1),\qquad
 t^{\overline j}=t(t+1)\cdots(t+j-1),\qquad j\ge1,
\]
and $t^{\underline0}=t^{\overline0}=1$. Thus $t^{\overline j}=(-1)^j(-t)^{\underline j}$ and $\binom tj=t^{\underline j}/j!$. In particular these factorial powers are not ordinary exponentiation.

\subsection{The clique partitioning polytope}
The binary atomic supports are precisely the incidence vectors of clique partitions of the complete graph $K_n$. Their convex hull is the classical \emph{clique partitioning polytope} (CPP), studied in particular by Gr\"otschel and Wakabayashi \cite{GWcut,GWfac}:
\begin{equation}\label{eq:cpp}
 \operatorname{CPP}_n=\mathcal C_n=\operatorname{conv}\{x(P):P\in\Pi_n\}\subseteq[0,1]^{E_n}.
\end{equation}
We use $\mathcal C_n$ as a short notation for this established polytope. Every partition vector is a vertex because it is a binary vector: if a binary vector is a convex combination of other binary vectors, every positive-weight vector must agree with it in each coordinate. The polytope contains $0$ and all $N$ unit vectors, and so is full-dimensional. Its open spine is interior: the simplex on these $N+1$ points has interior barycentre $(N+1)^{-1}\one$, and each open segment from that point to an endpoint of the spine is interior. The fixed-point set under relabelling is exactly the spine, since the action is transitive on pairs. The vertex barycentre is $(B_{n-1}/B_n)\one$, by identifying the labels of a prescribed pair; here and below $B_k$ denotes the $k$th Bell number.

Every partition vector satisfies the triangle inequalities
\[
 q_{ij}+q_{jk}-q_{ik}\le1\qquad(i,j,k\text{ distinct}),
\]
and the inequalities obtained by permuting the labels. Hence the same holds throughout the convex hull. They give a standard linear relaxation of the CPP, rather than a complete description in general \cite{GWfac}. We do not use its full facet theory. Since the CPP is convex, its Euclidean length metric agrees with the ambient chord metric and is CAT(0). The minimum-transitive realization considered in Section~3 has the same binary vertices but a different, generally nonconvex geometry. Its convex hull will be exactly $\mathcal C_n$. We study AMLE level hypersurfaces in ambient Euclidean pair coordinates at the interior spine points of this polytope.

\subsection{Canonical atomic interpolation}
Let $L$ be a finite atomistic lattice with atom set $A_L$. For $u\in L$, write $A(u)=\{a\in A_L:a\le u\}$. Atomisticity means $u=\bigvee A(u)$, so distinct elements have distinct supports. Let $\widehat f$ denote the M\"obius inversion from below
of $f:L\to\mathbb R$, defined by
$f(v)=\sum_{u\le v}\widehat f(u)$, or equivalently
$\widehat f(v)=\sum_{u\le v}\mu(u,v)f(u)$,
where $\mu$ is the M\"obius function of $L$ \cite{Rota}.
\begin{definition}[Atomic multilinear extension]
The AMLE of $f$ is the square-free polynomial
\begin{equation}\label{eq:amle}
 \boxed{\AMLE_f(q)=\sum_{u\in L}\widehat f(u)\prod_{a\in A(u)}q_a.}
\end{equation}
Its domain is all of $\mathbb R^{A_L}$; the unit cube is the distinguished bounded domain. The empty product is one.
\end{definition}
\begin{theorem}[Canonical interpolation]\label{thm:interp}
Evaluation on $\{\one_{A(u)}:u\in L\}$ is a linear isomorphism from
\[
 \mathcal M_L=\operatorname{span}\left\{\prod_{a\in A(u)}q_a:u\in L\right\}
\]
to $\mathbb R^L$, with inverse $f\mapsto\AMLE_f$. The extension commutes with every lattice automorphism.
\end{theorem}
\begin{proof}
The monomials are distinct, and the evaluation of the monomial indexed by $u$ at the vector of $v$ is $\one_{\{u\le v\}}$. The evaluation matrix is the zeta matrix, triangular with unit diagonal under a linear extension. Its inverse is M\"obius inversion. A lattice automorphism permutes atoms, preserves order and commutes with this inversion.
\end{proof}
The restriction to $\mathcal M_L$ is essential for uniqueness. For instance, on $\Pi_3$ the nonzero multilinear polynomial $xy(1-z)$ vanishes at all partition vertices, where $x,y,z$ denote the three pair coordinates.

For $L=\Pi_n$ write $\mathcal M_n=\mathcal M_{\Pi_n}$. Its dimension is the Bell number $B_n$. In particular, it is much smaller than the $2^N$-dimensional unrestricted multilinear space for large $n$. On a Boolean lattice, \eqref{eq:amle} is the usual MLE in coefficient form. For a partition lattice, only supports that are disjoint unions of cliques occur. For instance, atomic size has M\"obius coefficients one at the atoms and zero elsewhere, so $\AMLE_s(q)=\sum_{a\in E_n}q_a$ is an affine reference with vanishing Hessian.

\subsection{Comparison with Boolean interpolation}
For $D\subseteq E_n$, let $P_D$ be the partition into connected components of $([n],D)$, equivalently $\bigvee_{a\in D}a$. A partition function gives two natural Boolean functions on edge subsets:
\[
 g_{\rm cl}(D)=f(P_D),\qquad
 g_\mu(D)=\sum_{P:A(P)\subseteq D}\widehat f(P).
\]
Their ordinary Boolean MLEs agree on partition vertices. The second is exactly $\AMLE_f$, by the coefficient formula for Boolean inversion. The first is the expectation of $f(P_G)$ when the edges of a random graph $G$ are independent with probabilities $q_a$. These extensions are generally different.
\begin{example}[Three labels]
Let $f$ be the indicator of the top of $\Pi_3$, and write the three pair coordinates as $x,y,z$. Then
\[
 \AMLE_f=xyz,\qquad (g_{\rm cl})^{ML}=xy+xz+yz-2xyz.
\]
Their diagonal restrictions are $t^3$ and $3t^2-2t^3$. Thus identical partition-vertex values do not determine the differential geometry of an arbitrary extension. The AMLE specifies a particular canonical choice.
\end{example}
Nor does the AMLE generally preserve monotonicity on the full cube. For the increasing partition function which is zero at the bottom of $\Pi_3$ and one elsewhere, its AMLE is $x+y+z-2xyz$, with negative partial derivatives at diagonal points $t>1/\sqrt2$. This is distinct from the closure-induced extension, which preserves monotonicity by its probabilistic interpretation.

\section{Minimum-transitive realizations and atomic orthoschemes}
Following the classical framework of fuzzy transitivity \cite{Zadeh,Grig}, for a triangular norm $T$ consider the similarities $q\in[0,1]^{E_n}$ satisfying $q_{ij}\ge T(q_{ik},q_{jk})$ for all distinct labels (with unit diagonal understood). Write $\U$, $\Pill(n)$ and $\mathcal L_n$ for the regions associated with minimum, product and $T(a,b)=\max(0,a+b-1)$, respectively. The inequalities
\[
 \min(a,b)\ge ab\ge\max(0,a+b-1)
\]
imply $\U\subseteq\Pill(n)\subseteq\mathcal L_n$. All three have precisely the same binary points $x(\Pi_n)$, since the three operations coincide with conjunction on binary inputs. We equip $\U$ with its intrinsic Euclidean length metric, denoted by $d_{\rm intr}$.
The chambers below are the bounded similarity versions of the contraction cones in \cite[Section~2]{FHKT}. We give the threshold proof to make the face identifications explicit.
\begin{lemma}[Chain simplices]\label{lem:chain}
The minimum region is the embedded order complex of the partition lattice.
Each saturated chain gives a Euclidean orthoscheme whose successive
squared lengths are the products of the two merging block sizes.
\end{lemma}
\begin{proof}
For \(0<t\le1\) set \(i\sim_t j\) if \(i=j\) or \(q_{ij}\ge t\).
Transitivity follows from the minimum inequality. The partitions \(P_t\)
refine as \(t\) increases, and
\[
 q=\int_0^1 x(P_t)\,dt .
\]
This is a finite sum over intervals between coordinate levels and the
endpoints 0 and 1. Their lengths give convex coefficients. Any finite
chain extends to a maximal chain from $\bot$ to $\top$.

Conversely, let \(q=\sum_{i=0}^h\theta_i x(P_i)\) on a strict chain
\(P_0<\cdots<P_h\), with \(\theta_i>0\) and
\(\sum_{i=0}^h\theta_i=1\). Put
\(u_i=\sum_{j=i}^h\theta_j\), \(u_{h+1}=0\).
On \(u_{i+1}<t\le u_i\) the threshold support is exactly \(A(P_i)\):
a pair first introduced at \(P_j\) has value \(u_j\), and an absent
pair has value zero. Thus every threshold is an equivalence relation.
If a minimum inequality failed, a threshold between its two sides
would violate transitivity. The positive barycentric support and all
its coefficients are therefore recovered from \(q\), even on boundary
faces. The hulls of any two chains intersect exactly in the hull of
their common vertices, with the empty hull allowed.

The support increments of a strict chain are nonempty and disjoint, so
the successive edge vectors are linearly independent and perpendicular.
A merger of blocks \(A,B\) introduces \(A\times B\) as unordered cross
pairs, giving squared length \(|A||B|\). The faces are all subchains.
This gives a finite Euclidean simplicial complex, including the
single-vertex case. Its dimension is \(n-1\).
\end{proof}

\begin{corollary}[Convex hull and relaxation]\label{cor:cpp}
The continuous minimum-transitive realization has precisely the classical clique partitioning polytope as its convex hull. More explicitly,
\[
 \mathcal S_n\subseteq\U\subseteq\mathcal C_n\subseteq\mathcal L_n\subseteq[0,1]^{E_n},
 \qquad \operatorname{conv}(\U)=\mathcal C_n.
\]
\end{corollary}
\begin{proof}
The chain-simplex lemma gives $\U\subseteq\mathcal C_n$, while all partition vertices belong to $\U$. Taking convex hulls proves equality. Every maximal chain contains both endpoints, so its simplex contains the spine, and the inclusion $\mathcal C_n\subseteq\mathcal L_n$ follows from the linear triangle inequalities in Subsection~2.2. The companion inclusion $\U\subseteq\Pill(n)\subseteq\mathcal L_n$ follows from the pointwise order of the three triangular norms. No additional inclusion between the Pillow and the CPP is used.
\end{proof}

\begin{lemma}[Length metric]\label{lem:length}
The piecewise Euclidean metric obtained by gluing these simplices is
the intrinsic Euclidean length metric. It is geodesic.
\end{lemma}
\begin{proof}
Segmented paths in the simplices have their ambient arc lengths. Conversely,
given a continuous rectifiable path on \([0,1]\), at its initial time choose
a closed simplex visited arbitrarily soon to the right. It contains the
current point by closedness. Replace the subpath up to its last visit by
the segment between the two points in that simplex. If time remains, repeat
on the remaining subpath. Finiteness ensures such a simplex exists and no
previously chosen simplex can be chosen again. This shortens to a segmented
path, proving equality of the infima. For fixed endpoints a minimizing
sequence of such paths can use a fixed sequence of distinct simplices
after passing to a subsequence. Consecutive transition points range over
compact common faces. Their limiting sequence realizes the infimum by
continuity of the sum of segment lengths. The resulting path with arc-length
parametrization is a geodesic. All points connect via the finest partition.
\end{proof}

\section{The spherical link of the spine}
\begin{lemma}[Normal edge length]\label{lem:angle}
For \(\bot<P<Q<\top\), the edge between \(P,Q\) in the normal
link of the diagonal has length
\[
 \theta(P,Q)=\arccos\sqrt{\frac{s(P)(N-s(Q))}{s(Q)(N-s(P))}}.
\]
\end{lemma}
\begin{proof}
At \(t\one\), \(0<t<1\), every incident simplex containing the diagonal
has both endpoint barycentric coefficients positive at the point. Its
tangent cone splits orthogonally into the diagonal line and the positive
span of the projections \(y(P)=x(P)-s(P)\one/N\) of its remaining
vertices. Indeed infinitesimal motion along the diagonal is free in
both directions while the coefficients of the other vertices start at
zero. Intersect the normal cone with the unit sphere. Rays for proper
partitions in a common flag span spherical simplices. The face for
\(P,Q\) is the shorter great-circle arc in their two-dimensional
positive span. Distinct flags glue along their common faces by
Lemma~\ref{lem:chain} (equivalently, lift normal vectors locally using the free
line coordinate). Thus the graph or complex here is the \emph{normal}
link of an edge. The full link of an interior point also has the two
tangent directions along the edge.
Writing \(p=s(P),\,q=s(Q)\), nested supports give
\(\langle y(P),y(Q)\rangle=p-pq/N\) and
\(\|y(P)\|^2=p-p^2/N\). Since \(0<p<q<N\), normalization gives the
displayed acute angle. Its arc realizes also the intrinsic endpoint
distance: every spherical path has length at least its ambient spherical
distance. This does not assign ambient angular distances to nonincident
vertices. The formula is also Brady--McCammond's Proposition 4.8
in an \(N\)-dimensional \emph{Boolean} chamber, taking the three gaps
\(p,q-p,N-q\) \cite{BM}.
\end{proof}

\begin{theorem}[Four-label obstruction and systole]\label{thm:hex}
The normal link for four labels has intrinsic spherical systole
(shortest length of a nonconstant closed local geodesic)
\(2\alpha+4\beta<2\pi\), where
\(\alpha=\arccos\sqrt{2/5}\) and \(\beta=\arccos(1/\sqrt5)\).
There are precisely twelve unoriented shortest circuits up to cyclic
reparametrization, forming one orbit under relabelling.
\end{theorem}
\begin{proof}
The underlying graph is the fine subdivision of the Petersen graph
in \cite[Fig.~5]{AK} and \cite[Example~1.1]{FS}. We compute its lengths
in pair coordinates. The sole proper ranks are the six single-pair atoms and the seven
two-block partitions. Three of the latter consist of two disjoint pairs
(type \(22\), size 2); four have a triple (type \(31\), size 3).
An atom has size 1 and lies below a coatom exactly when its pair is
contained in a block. There are \(3\cdot2+4\cdot3=18\) edges.
There are no link faces of higher dimension. Lemma~\ref{lem:angle}
with \(N=6\) gives \(\alpha\) at type \(22\) and \(\beta\) at type \(31\).

Omitting singleton blocks when unambiguous, the cyclic list
\[
 12,\quad 12|34,\quad 34,\quad 134,\quad 13,\quad 123,\quad 12
\]
visits distinct vertices before returning, and each incident atom is in
the indicated coatom. Suppress the bivalent vertex \(12|34\) and
interchange labels 1 and 2. This gives the five-cone cycle of
\cite[Fig.~1]{Lin}. Its length in the right-angled orthant metric
of that paper is \(5\pi/2\). We use the angles from Lemma~\ref{lem:angle}.

Every nonbacktracking circuit of a metric graph
is locally geodesic: a sufficiently small neighbourhood of a vertex is
a star, and passage between distinct arms minimizes length there. The
circuit has length \(2\alpha+4\beta\). Both angles are acute,
\(0<\pi-2\beta<\pi\), and
\[
 \cos(\pi-2\beta)=1-2\cos^2\beta=3/5,\qquad
 \cos^2\alpha=10/25>9/25 .
\]
Strict decrease of cosine on \([0,\pi]\) proves the strict inequality.

For minimality, two distinct atoms have exactly one common coatom, their
join. A four-circuit would give two atoms with two common coatoms.
Bipartiteness excludes odd circuits. A six-circuit corresponds precisely
to three atoms whose three pairwise joins are distinct. If a disjoint
pair of atoms occurs, it is the unique complementary pair in the triple.
There are three such pairs and four choices of the third atom. All yield
the length above, and permutations act transitively on the choices.
If all pairs intersect, the three edges of \(K_4\) form a triangle or
a star. A triangle has one common join and gives no circuit. Each of the
four stars gives length \(6\beta>2\alpha+4\beta\). Every circuit of at
least eight edges has length at least \(8\alpha>2\pi\), since
\(\cos^2\alpha=2/5<1/2\). A shortest closed local geodesic is a simple
circuit: a reduced closed walk containing a repeated vertex contains a
simple circuit of smaller length. This proves both the systole and the
classification; in fact these twelve are the only simple circuits shorter
than \(2\pi\), since \(\cos^2\beta=1/5<1/4\).
\end{proof}

\begin{theorem}[Intrinsic classification]\label{thm:class}
For \(n\ge1\), \((\U,d_{\rm intr})\) is \(\CAT(0)\) if and only if \(n\le3\).
\end{theorem}
\begin{proof}
In a locally \(\CAT(0)\) finite Euclidean complex every cell's normal
link is \(\CAT(1)\). A \(\CAT(1)\) space contains no closed local geodesic
shorter than \(2\pi\) \cite{BH,BM}. For example its two half-loops would be
distinct local geodesics of length \(<\pi\) between the same endpoints,
which must be unique geodesics. Theorem~\ref{thm:hex} violates this necessary
condition along the open diagonal at \(n=4\).

For \(n>4\) extend a four-label vector by zero on every other pair.
Any triple meeting the new labels has at least two zero entries, so it
satisfies minimum transitivity. Restriction to the first four labels
preserves the original inequalities and is an orthogonal coordinate
projection. The extension preserves ambient lengths and restriction
does not increase them. Composing with paths and taking infima in both
directions gives equality of the intrinsic distances on the image.
If the larger space were \(\CAT(0)\), an intrinsic geodesic in the image
(Lemma~\ref{lem:length}) would be the unique ambient geodesic, for every
pair of image points. The image would be convex and would satisfy triangle
comparison with its own metric, contrary to the four-label result.

For \(n=1,2\) the region is a point or a segment. For \(n=3\) it is
three closed Euclidean triangles with pairwise intersection exactly the
diagonal. The diagonal is a closed straight segment in each. Glue two
triangles there by Reshetnyak's theorem \cite{BH}. The diagonal stays
isometric (even the ambient chord is a lower bound for any path) and
therefore convex by uniqueness of geodesics in this first \(\CAT(0)\)
union. Glue the third triangle along it. Lemma~\ref{lem:length}
identifies the resulting metric. The three-label case also appears in the author's earlier notes \cite[Theorem~4.1]{R}.
\end{proof}

\section{Companion metrics and ultrametric geometry}
Complementing all off-diagonal entries, \(d=\one-q\), is an ambient
Euclidean isometry. It carries the minimum region onto the bounded
pseudo-ultrametrics (\(0\le d_{ij}\le1\) and
\(d_{ij}\le\max(d_{ik},d_{jk})\)), hence is a global intrinsic isometry.
For the maximum-on-cycles convention this is the cube truncation of the
graphic Bergman fan: a unique maximum on a cycle would exceed every edge
of the complementary path, violating the iterated strong triangle inequality;
triangles supply the converse. Constants give the fan's lineality.
At an open diagonal point the cube bounds are inactive, so the normal
link is exactly its mean-zero spherical Bergman complex with its induced
spherical length metric, up to antipodal sign convention \cite{AK}.
Even if distance is first computed in the full pair-coordinate fan, its
restriction to the cube section gives the same answer: clipping each entry
to the unit interval commutes with maximum, preserves all strong triangle
inequalities, fixes the section and never increases Euclidean path lengths.
The whole compact set is neither the unbounded fan nor its spherical link.

In ordered pair-level coordinates \(h_i\) on a chamber, the line
element is \(\sum_i a_i b_i\,dh_i^2\). Changing the label-pair level
of a \(2+2\) merger moves four coordinates simultaneously. Giving each
event time one coordinate instead leads to the ordinary rank orthoscheme
after the same time truncation. For four labels each rank-based normal
edge has length \(\pi/3\), so the displayed circuit there has length
\(2\pi\). Split-length orthants, inter-event intervals, tropical projective
distances and ambient cophenetic chords give yet other metrics. The
fine and coarse Bergman decompositions \emph{do} give identical
intrinsic lengths when their common embedded Euclidean support is
retained. In particular removing each bivalent \(22\) vertex gives the
familiar Petersen graph \cite{AK,FS}; the joined edge then has length
\(2\alpha\). Its remaining edges have length \(\beta\).

\begin{proposition}[Companion domains]\label{prop:others}
The positive Pillow with logarithmic Euclidean distance and the
{\L}ukasiewicz region with Euclidean distance are complete \(\CAT(0)\)
spaces in every size. The full Pillow under coordinatewise multiplication
is a commutative monoid whose idempotent semilattice is \(\Pi_n\) under meet.
\end{proposition}
\begin{proof}
For the two scalar transformations see \cite[Theorem~1 and Example~1]{Grig}.
On \((0,1]^N\) let \(d=-\log q\) coordinatewise. Product inequalities
become ordinary triangle inequalities, and \(d\ge0\). Conversely
\(e^{-d}\) restores the original vector from every point of the closed
convex semimetric cone (zero distances between distinct labels are
allowed). For \(d_{\log}(p,q)=\|\log p-\log q\|_2\) this map is an
isometry by definition. Completeness, comparison, and uniqueness of
straight segments pull back. The constant-speed geodesic has coordinates
\(p_{ij}^{1-t}q_{ij}^t\). Approaching a zero coordinate forces unbounded
logarithmic distance from any fixed positive point. Such points are
outside this metric completion.

Multiplying the two nonnegative product-transitivity inequalities
for \(p,q\) proves closure. The constant one is the unit.
Associativity and commutativity hold coordinatewise. An idempotent
has only zero and one coordinates and hence is \(x(P)\) by the binary
skeleton. Intersecting two equivalence relations gives their meet for
refinement, so \(x(P)x(Q)=x(P\wedge Q)\) coordinatewise.

Finally \(d=\one-q\) sends the {\L}ukasiewicz inequalities exactly to
\(d_{ij}\le d_{ik}+d_{jk}\) within the cube. This gives
\(\mathrm{MET}_n\cap[0,1]^N\), a closed convex polytope, with its usual
straight geodesics. No perimeter inequalities are imposed. The CAT(0)
question for the full Pillow with intrinsic Euclidean pair lengths
is not settled here.
\end{proof}

\section{Differential geometry of invariant AMLEs}
Let $F=\AMLE_f$ for $f:\Pi_n\to\mathbb R$. For a set $D\subseteq E_n$ of distinct pairs, write $\partial_D=\prod_{a\in D}\partial_{q_a}$.
\begin{lemma}[Join-indexed derivatives]\label{lem:deriv}
For all $q\in\mathbb R^{E_n}$,
\[
 \partial_D F(q)=\sum_{P\ge P_D}\widehat f(P)\prod_{a\in A(P)\setminus D}q_a.
\]
In particular repeated differentiation in any coordinate vanishes.
\end{lemma}
\begin{proof}
A square-free monomial survives exactly when it contains every variable indexed by $D$. This is equivalent to $P_D\le P$.
\end{proof}
The spine polynomial of $f$ is
\[
 \phi_f(t)=F(t\one)=\sum_{P\in\Pi_n}\widehat f(P)t^{s(P)}.
\]
Assume henceforth in this section that $n\ge2$ and $f$ is invariant under relabelling. The gradient then satisfies
\begin{equation}\label{eq:grad}
 \nabla F(t\one)=\frac{\phi_f'(t)}{N}\one.
\end{equation}
Indeed the gradient is fixed by the action and its sum of coordinates is the diagonal derivative. Thus $t\one$ is a regular point of the defining function precisely when $\phi_f'(t)\ne0$; under this condition the corresponding level is locally a smooth hypersurface. At an open regular spine point its tangent space is $\one^\perp$. We orient it by the upward unit normal, equal to $\one/\sqrt N$ at the intersection. Locally this is the normalized gradient multiplied by the constant sign of $\phi_f'(t)$. For the convention $S=-D\nu$, the shape operator is
\begin{equation}\label{eq:shape}
 S=-\frac{\sqrt N}{\phi_f'(t)}D^2F(t\one)\big|_{\one^\perp}.
\end{equation}
This formula follows by differentiating the normalized gradient and projecting onto the tangent space; the signed denominator is essential.

\subsection{Two transverse curvature classes}
Suppose $n\ge4$. For distinct pairs define $A_1$ to be the adjacency matrix for pairs sharing a label, and $A_2$ for disjoint pairs. Let
\[
 v_f(t)=\partial_{12}\partial_{13}F(t\one),\qquad
 w_f(t)=\partial_{12}\partial_{34}F(t\one),
\]
where subscripts denote pair coordinates. Symmetry and multilinearity give $D^2F(t\one)=v_f A_1+w_f A_2$.
\begin{theorem}[Principal curvatures]\label{thm:curv}
At a regular open spine point, the tangent space splits orthogonally as
\[
 V_1=\{x:x_{ij}=u_i+u_j,\ \sum_i u_i=0\},\qquad
 V_2=\{x:\sum_{j\ne i}x_{ij}=0\ \text{for all }i\}.
\]
The dimensions are $d_1=n-1$ and $d_2=n(n-3)/2$. The shape operator acts on these spaces by the scalars
\begin{align}
 \kappa_1&=-\frac{\sqrt N}{\phi_f'}\big[(n-4)v_f-(n-3)w_f\big],\label{eq:k1}\\
 \kappa_2&=-\frac{\sqrt N}{\phi_f'}(w_f-2v_f).\label{eq:k2}
\end{align}
The arguments are $t$ throughout. If the scalars coincide their multiplicities are added.
\end{theorem}
\begin{proof}
Let $M$ be the unsigned label-pair incidence matrix, with $M_{ia}=1$ for $i\in a$. Then $M^{\mathsf T}M=2I+A_1$, $MM^{\mathsf T}=(n-2)I+J_n$, and $A_2=J_N-I-A_1$. Here $J_k$ is the $k$ by $k$ all-ones matrix. The image under $M^{\mathsf T}$ of the zero-sum label space is $V_1$, and $\ker M=V_2$. They are orthogonal with dimensions summing to $N-1$. On $V_1,V_2$ the eigenvalues of $A_1$ are $n-4,-2$, respectively; those of $A_2$ are $-(n-3),1$. These are the nonconstant eigenspaces of the classical Johnson scheme $J(n,2)$, obtained here directly from incidence. Substitution in \eqref{eq:shape} proves the result.
\end{proof}
Recall that a point of a smooth hypersurface is called
\emph{umbilic} if all its principal curvatures coincide,
or equivalently if its shape operator is a scalar
multiple of the identity.

For $n=3$ there is only the overlapping class, with Hessian eigenvalue $-v_f$ on the two-dimensional tangent space; hence every regular spine intersection is umbilic. For $n=2$ a regular level is zero-dimensional and we do not define its mean curvature. The two-class conclusion for $n\ge4$ concerns only spine intersections, not a global isoparametric property of the hypersurface.

\subsection{Curvature polynomials}
Define binomial block moments
\[
 c_j(P)=\sum_{B\in P}\binom{|B|}{j}\quad(j\ge1),
\]
so $c_1=n$ and $c_2=s$. In addition to $\phi_f$, put
\[
 \chi_f(t)=\sum_{P\in\Pi_n}\widehat f(P)c_3(P)t^{s(P)}.
\]
\begin{theorem}[Two-polynomial reduction]\label{thm:twopoly}
For $n\ge4$ and $0<t<1$,
\begin{align}
 v_f(t)&=\frac{\chi_f(t)}{\binom n3 t^2},\label{eq:v}\\
 w_f(t)&=\frac{\tfrac12t^2\phi_f''(t)-3\chi_f(t)}{3\binom n4 t^2}.\label{eq:w}
\end{align}
Thus $\phi_f,\chi_f$ determine the full second-order spine jet and the second fundamental form at all regular spine intersections. Conversely, the second-order jet determines both polynomials.
\end{theorem}
\begin{proof}
Within $A(P)$ the number of unordered overlapping pair-of-pairs is $3c_3(P)$: each within-block triple contributes three pairs of its edges. The number of disjoint pair-of-pairs is therefore $\binom{s(P)}2-3c_3(P)$. Over the entire label set there are $3\binom n3$ overlapping and $3\binom n4$ disjoint pair-of-pairs. Average the mixed derivatives in Lemma~\ref{lem:deriv} over these two classes, using invariance. This yields \eqref{eq:v} and \eqref{eq:w}. Together with \eqref{eq:grad} these determine the second jet. Conversely, $F(t\one)$ and any overlapping mixed derivative recover $\phi_f$ and $\chi_f$.
\end{proof}
The quotients above extend polynomially at $t=0$, since the terms counting two present pairs have atomic size at least two.
\begin{definition}[Spine curvature anisotropy and bending variance]
For a regular open spine point and $n\ge4$, define
\begin{align*}
 \mathcal K_f(t)&=\kappa_1(t)-\kappa_2(t),\\
 \mathcal V_f(t)&=\frac{1}{N-1}\|S-\mathcal H_f I\|_{\HS}^2,
 \qquad \mathcal H_f(t)=\frac{\tr S}{N-1}.
\end{align*}
The sign of $\mathcal K_f$ uses the upward orientation and the specified order of the two eigenspaces. The variance is orientation independent.
\end{definition}
\begin{corollary}[Curvature invariants]\label{cor:invariants}
Writing $\Psi_f=v_f-w_f$, we have
\begin{align}
 \mathcal H_f&=\frac{\phi_f''}{(N-1)\sqrt N\,\phi_f'},\label{eq:mean}\\
 \mathcal K_f&=-\frac{(n-2)\sqrt N}{\phi_f'}\Psi_f,\label{eq:anis}\\
 \mathcal V_f&=\frac{d_1d_2}{(N-1)^2}\mathcal K_f^2.\label{eq:var}
\end{align}
In particular $\|S\|_{\HS}^2/(N-1)=\mathcal H_f^2+\mathcal V_f$. Umbilicity is equivalent to $v_f=w_f$, and the second fundamental form vanishes exactly when $v_f=w_f=0$.
\end{corollary}
\begin{proof}
The normal Hessian eigenvalue is $\phi_f''/N$ by symmetry. Its trace is zero by multilinearity, so the tangential trace equals $-\phi_f''/N$. Equation~\eqref{eq:shape} gives \eqref{eq:mean}. Subtracting \eqref{eq:k2} from \eqref{eq:k1} gives \eqref{eq:anis}. The variance of two values with weights $d_1/(N-1)$ and $d_2/(N-1)$ gives \eqref{eq:var}; the trace-free decomposition is orthogonal. If the shape operator is zero, the equations give $w_f=2v_f$ and then $-(n-2)v_f=0$. The converse is immediate.
\end{proof}
We use the term \emph{bending} to refer to the
extrinsic curvature of the level hypersurface,
as measured by its shape operator $S$.
In particular, bending vanishes precisely when $S=0$.

By the Euclidean Gauss equation, the sectional curvatures on planes spanned by principal directions are the corresponding products of principal curvatures. In particular the intrinsic scalar curvature of the smooth level hypersurface at the intersection equals $(\tr S)^2-\tr(S^2)$, or
\[
 (N-1)\big[(N-2)\mathcal H_f^2-\mathcal V_f\big].
\]
These are curvatures of the hypersurface, not of the straight spine itself and not of the minimum-transitive singular complex.

\section{Atomic-size fibres and curvature tuning}
\subsection{The information rank}
Write $\lambda\vdash n$ for an integer partition type, $m_j(\lambda)$ for the multiplicity of block size $j$, and
\[
 o_\lambda=\frac{n!}{\prod_j(j!)^{m_j(\lambda)}m_j(\lambda)!},\qquad
 z_\lambda=o_\lambda\widehat f(\lambda).
\]
The variables $z_\lambda$ are unrestricted real coordinates for invariant functions. Define the fibre $\Lambda_{n,m}=\{\lambda\vdash n:s(\lambda)=m\}$. Let $S(n)$ be the number of nonempty fibres and $C(n)$ the number on which $c_3$ is nonconstant.
\begin{theorem}[Exact second-order information rank]\label{thm:rank2}
For $n\ge4$, the rank of the map from invariant partition functions to their complete second-order spine jets is $S(n)+C(n)$. Its kernel has dimension $p(n)-S(n)-C(n)$, where $p(n)$ is the number of integer partitions of $n$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:twopoly} the jet is equivalent to $(\phi_f,\chi_f)$. On a fixed fibre the two coefficients of $t^m$ are
\[
 a_m=\sum_{\lambda\in\Lambda_{n,m}}z_\lambda,\qquad
 b_m=\sum_{\lambda\in\Lambda_{n,m}}c_3(\lambda)z_\lambda.
\]
These rows have rank one when the second is a scalar multiple of the first, and two otherwise. Distinct fibres have disjoint column sets and independent polynomial coefficients. Summing the ranks gives the assertion.
\end{proof}
The joint spectrum $\{(s(\lambda),c_3(\lambda)): \lambda\vdash n\}$ therefore controls precisely which extra information is obtained by the second derivative beyond the diagonal restriction and the redundant first derivative. On a constant-$c_3$ fibre one must have $b_m=c_3a_m$; otherwise $a_m,b_m$ are arbitrary real numbers.

\subsection{Equal spine polynomials, different curvature}
\begin{example}[Triangle and matching]\label{ex:triangle}
For $n=6$ consider the two types $\lambda=(3,1,1,1)$ and $\mu=(2,2,2)$, and take $z$ equal to one on the indicated type and zero elsewhere. Both have $\phi=t^3$, but $\chi_\lambda=t^3$ and $\chi_\mu=0$. Equations~\eqref{eq:k1}--\eqref{eq:w} give
\[
\begin{array}{c|cc}
 &\kappa_1&\kappa_2\\ \hline
 \lambda&-\sqrt{15}/(30t)&\sqrt{15}/(30t)\\
 \mu&\sqrt{15}/(15t)&-\sqrt{15}/(45t)
\end{array}
\]
with multiplicities $5,9$. Both have $\mathcal H=1/(7\sqrt{15}\,t)$, but their signed anisotropies are opposite in sign. The diagonal polynomial, and hence the mean curvature at every open spine point, does not determine the trace-free shape operator.
\end{example}
\begin{example}[Second-order indistinguishability]
For $n=9$, the types $(4,1^5)$, $(3,3,1^3)$ and $(3,2,2,2)$ all have atomic size six, with triple counts $4,2,1$. The signed orbit coefficient vector $(1,-3,2)$ annihilates both curvature polynomials. Equivalently, the AMLE concentrated on the middle type has the same second-order spine jet as the mixture of the first and third with weights $1/3,2/3$. These are distinct AMLEs. Thus even the full second-order data cannot generally reconstruct an invariant partition function.
\end{example}

\subsection{Umbilicity and nonnegative mixtures}
Throughout this subsection assume $n\ge4$.
The identity
\begin{equation}\label{eq:psi}
 \Psi_f(t)=\frac{n+1}{4\binom n4t^2}
 \left[\chi_f(t)-\frac{2}{3(n+1)}t^2\phi_f''(t)\right]
\end{equation}
follows by subtracting \eqref{eq:w} from \eqref{eq:v}. It gives a complete polynomial criterion for umbilicity at every regular spine point, provided $\phi_f$ is nonconstant. Indeed, the regular points then include an open interval, and a polynomial vanishing there vanishes identically.

Restrict now to a nonempty fibre $m>0$ with nonnegative orbit coefficients summing to one. Then $\phi=t^m$ and $\chi=\bar c_3t^m$, where $\bar c_3$ is the weighted mean of the triple counts. Set
\[
 c^*_{n,m}=\frac{2m(m-1)}{3(n+1)},\qquad
 L_n(m)=\min_{\lambda\in\Lambda_{n,m}}c_3(\lambda),\qquad
 U_n(m)=\max_{\lambda\in\Lambda_{n,m}}c_3(\lambda).
\]
\begin{proposition}[Fibrewise curvature tuning]\label{prop:tune}
For a normalized nonnegative mixture on this fibre, all open spine points are regular, and
\[
 \mathcal H_f(t)=\frac{m-1}{(N-1)\sqrt N\,t},\qquad
 \mathcal K_f(t)=-\frac{(n-2)(n+1)\sqrt N}{4m\binom n4\,t}(\bar c_3-c^*_{n,m}).
\]
The attainable values of $\bar c_3$ form exactly $[L_n(m),U_n(m)]$. Umbilicity is attainable if and only if $c^*_{n,m}$ belongs to this interval. Both signs of anisotropy are attainable precisely when it belongs to its interior.
\end{proposition}
\begin{proof}
The regularity and mean curvature follow from $\phi'=mt^{m-1}$. Substitute in \eqref{eq:anis} and \eqref{eq:psi}. All weighted means are realized by convex mixtures of the extreme types, and none lie outside their interval.
\end{proof}
For completeness, two elementary bounds on the interval can be useful. For $m>0$ put $b=\lfloor(1+\sqrt{1+8m})/2\rfloor$. Then
\[
 \max\left(0,\left\lceil\frac{2m^2/n-m}{3}\right\rceil\right)
 \le L_n(m)\le U_n(m)\le\frac{(b-2)m}{3}.
\]
The upper bound follows because each block has size at most $b$ and $\binom{k}{3}=(k-2)\binom{k}{2}/3$ for $k\ge2$. For the lower bound let $d_i$ denote the degree of label $i$ in the union of within-block cliques. Then $\sum d_i=2m$ and $3c_3=\sum_i\binom{d_i}2$, so Cauchy--Schwarz gives the bound. Moreover $L_n(m)=0$ exactly when $2m\le n$, because triangle-free unions of cliques consist only of pairs and singletons.
\begin{corollary}[An explicit umbilic mixture]\label{cor:mixture}
Let $b\ge3$, $n\ge b(b-1)$, and $m=\binom b2$. Take the orbit-normalized AMLEs of the type with one $b$-block and the type with $m$ pair blocks, filling the unused labels with singletons. The mixture with weights $(b+1)/(n+1)$ and $(n-b)/(n+1)$, respectively, is umbilic at every open spine point, while the two pure types have anisotropies of opposite signs.
\end{corollary}
\begin{proof}
The two triple counts are $\binom b3$ and zero. The stated weights are positive and sum to one. Their mean triple count equals $c^*_{n,m}$ because $2(m-1)=(b+1)(b-2)$. The threshold lies strictly between the two counts since $n>b$. Apply Proposition~\ref{prop:tune}.
\end{proof}
The resulting umbilic points are not flat: their mean curvature is strictly positive. This illustrates the difference between absence of anisotropy and absence of bending.

\section{Higher-order spine jets and reconstruction}
\subsection{Rank-truncated zeta data}
For $r\ge0$, let $\mathcal J_n^{(r)}(F)$ consist of the full derivatives of orders $0$ through $r$ at every $t\one$, $0<t<1$. These are jets of the defining polynomial, not just of its level sets. Put
\[
 Z_{f,t}(Q)=\sum_{P\ge Q}\widehat f(P)t^{s(P)}.
\]
\begin{theorem}[Rank-truncated reconstruction]\label{thm:jet}
For arbitrary partition functions, the order-$r$ spine jet is equivalent to the collection of polynomial-valued zeta sums $Z_{f,t}(Q)$ over $Q$ with $r(Q)\le r$. At a single strictly positive spine point, derivatives through order $n-1$ determine the entire partition function.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:deriv} gives $t^{|D|}\partial_D F(t\one)=Z_{f,t}(P_D)$. The component partition $P_D$ has rank at most $|D|$ because a forest spanning its components has $r(P_D)$ edges. Conversely, choose a spanning tree within each nonsingleton block of any $Q$. Their union $D_Q$ has $|D_Q|=r(Q)$ and $P_{D_Q}=Q$. This realizes every indicated zeta sum as a derivative multiplied by a known power of $t$. Repeated-coordinate derivatives vanish, which completes the equivalence.

At order $n-1$ every $Q$ occurs.
M\"obius inversion from above, using the same M\"obius
function $\mu$ as for inversion from below in
Subsection~2.3, at any fixed $t>0$ gives
\[
 \widehat f(P)=t^{-s(P)}\sum_{Q\ge P}\mu(P,Q)Z_{f,t}(Q),
\]
and the original $f$ follows by lower zeta summation.
\end{proof}
This result uses the join structure of the atomic supports and the fact that minimal generators of a partition are spanning forests. It is an application of ordinary M\"obius inversion, not a new general inversion principle.

\subsection{The invariant reconstruction order}
For invariant functions and an integer partition type
$\eta\vdash n$, fix any representative $Q_\eta\in\Pi_n$
with $\lambda(Q_\eta)=\eta$. Put
\[
 B_{\eta,\lambda}=\frac{|\{P:\lambda(P)=\lambda,\ Q_\eta\le P\}|}{o_\lambda}.
\]
By relabelling invariance, this quantity is independent
of the choice of representative $Q_\eta$.
For each atomic size $m$, let $B_{n,m}^{(r)}$ have these entries, with rows indexed by types $\eta$ of rank at most $r$ and columns by $\lambda\in\Lambda_{n,m}$.
Following Graham, Knuth and Patashnik \cite[p.~197]{GKP},
we use $[t^m]$ to denote the operator extracting the
coefficient of $t^m$ from a polynomial in $t$. Then
\[
 [t^m]Z_{f,t}(Q_\eta)=\sum_{\lambda\in\Lambda_{n,m}} B_{\eta,\lambda}z_\lambda.
\]
Define $\rho(n)$ to be the least jet order recovering every invariant AMLE from the full open spine.
\begin{corollary}[Exact finite-dimensional criterion]\label{cor:rho}
\[
 \rho(n)=\min\{r:\rank B_{n,m}^{(r)}=|\Lambda_{n,m}|\text{ for every nonempty fibre}\}.
\]
More generally the information rank at order $r$ is the sum of these matrix ranks.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:jet} reduces the invariant jet to one zeta polynomial for each row type. Coefficients of distinct powers of $t$ are independent, so each fibre is a separate linear system in its orbit coordinates.
\end{proof}
At order zero the only row is constant, and order one adds no information on a fibre because for $n\ge2$ every pair has the same inclusion probability $m/N$, and for $n=1$ there are no pairs. Order two gives Theorem~\ref{thm:rank2}.

\subsection{A block-moment description of every order}
The preceding matrices admit a useful description in terms of moments of block sizes. Give the variable $c_k$ weight $k-1$ for $k\ge2$. A monomial $\prod_{k=2}^n c_k^{e_k}$, with nonnegative
integer exponents $e_k$, has weighted degree
$\sum_{k=2}^n(k-1)e_k$. On each fibre $c_2=m$ is constant.
\begin{theorem}[Weighted block-moment characterization]\label{thm:moments}
On the set of types $\lambda\vdash n$, the span of the functions $B_{\eta,\lambda}$ with $r(\eta)\le r$ equals the span of all block-moment monomials of weighted degree at most $r$. Consequently on $\Lambda_{n,m}$ the row space of $B_{n,m}^{(r)}$ is precisely the span of the restrictions of
\[
 \prod_{k=3}^n c_k^{e_k},\qquad \sum_{k=3}^n(k-1)e_k\le r.
\]
\end{theorem}
\begin{proof}
A row type is determined by the sizes $k_1,\ldots,k_h\ge2$ of its nonsingleton blocks, the remaining labels being singletons. Let $K=\sum_i k_i$. For a fixed partition $P$ of type $\lambda$, let $D_{k_1,\ldots,k_h}(P)$ count the injective maps from $K$ distinguished positions, grouped into these $h$ groups, into $[n]$, such that the images of every group lie in one block of $P$. By relabelling, a uniformly chosen injection has success probability $B_{\eta,\lambda}$. Hence $D_{k_1,\ldots,k_h}(P)
=n^{\underline K}B_{\eta,\lambda}$ when $K\le n$,
using the falling factorial notation introduced
in Subsection~2.1. For $K>n$ define $D=0$. The rank of the row type is $\sum_i(k_i-1)$.

Let $C_k=k!c_k$. The product $\prod_i C_{k_i}(P)$ counts maps with the same within-group condition, injective separately on each group but not necessarily on their union. Classify them by their equality pattern on the distinguished positions. Such a pattern never identifies positions of the same group. Quotient the positions by equality and connect quotient positions belonging to a common original group. Every connected component must map into a single block of $P$. Thus the maps with the given equality pattern are counted by $D_{\ell_1,\ldots,\ell_j}(P)$, where the $\ell$'s are the component sizes. All these sizes are at least two. The component rank $\sum(\ell_i-1)$ is at most $\sum(k_i-1)$, because the quotient graph can be generated by the images of spanning trees in the original groups. The pattern with no identifications gives $D_{k_1,\ldots,k_h}$ itself. Each other pattern uses fewer than $K$ quotient positions.

This proves that any moment product of weighted degree at most $r$ lies in the span of the corresponding rows, including products with $K>n$ (their injective term is zero). Conversely, induction on $K$ expresses each $D$ as the moment product minus the contributions of patterns with fewer positions, all of rank at most $r$. The empty pattern gives the constant function. Scaling $C_k$ to $c_k$ does not change the span. Finally, on a fixed fibre every power of $c_2$ is constant, yielding the last assertion.
\end{proof}
Thus the third-order information on a fibre is the span of $1,c_3,c_4$ (omitting nonexistent indices). Order four adds $c_5,c_3^2$; higher orders introduce mixed moments as their weights permit. In particular the two second-order-indistinguishable AMLEs in the nine-label example have distinct third-order jets, since their averaged $c_4$ values are respectively zero and $1/3$.

\subsection{Bounds and open questions}
\begin{proposition}[An elementary full-spine bound]\label{prop:bound}
For $n\ge3$, $\rho(n)\le n-3$.
\end{proposition}
\begin{proof}
Within an atomic-size fibre, if $Q\le P$ and $s(Q)=s(P)$ then $Q=P$, since strict refinement increases atomic size. Therefore the row indexed by a type $\eta$ in the fibre isolates that type, with entry $1/o_\eta$ in its column and zero elsewhere. All types of at least three blocks have rank at most $n-3$ and hence are individually recovered by these rows. There is at most one remaining type in each fibre: a two-block type $(a,n-a)$ has size $\binom n2-a(n-a)$, which determines the unordered pair of block sizes, and the one-block type is alone in the top-size fibre. The constant row recovers the remaining coefficient.
\end{proof}
For $n=1,2$ the diagonal already separates all types. For $n\ge6$ the types $(3,1^{n-3})$ and $(2,2,2,1^{n-6})$ show $\rho(n)\ge2$; for $n\ge9$ the three types from the nine-label example, with extra singletons, show $\rho(n)\ge3$. The moment theorem reduces the general problem to interpolation on finite sets of joint block moments with a weighted-degree restriction. It remains to determine the exact reconstruction order, its asymptotic growth, and how much of the higher-order jet information can be captured by geometric invariants of the corresponding family of level hypersurfaces.

\section{Approximation theory of atomic multilinear extensions}\label{sec:approx}
\subsection{The Boolean precedent and the vertex inner product}
Hammer and Holzman \cite{HH} develop the least-squares approximation of pseudo-Boolean functions by multilinear polynomials of bounded degree. Their norm is the Euclidean norm on the values at all Boolean vertices. The corresponding norm for a partition function must instead be formed over the partition vertices. These constitute a proper subset of the Boolean vertices for $n\ge3$, and their coordinates are not independent. In addition, the lattice rank and the polynomial degree of an AMLE monomial can differ.

Throughout this section, a random partition $P$ is uniformly distributed on the \emph{labelled} partitions in $\Pi_n$. Write $\mathbb E$ for expectation under this measure, and define
\begin{equation}\label{eq:lsnorm}
 \langle f,g\rangle=\mathbb E[f(P)g(P)]=\frac1{B_n}\sum_{P\in\Pi_n}f(P)g(P),\qquad
 \|f\|^2=\langle f,f\rangle.
\end{equation}
By Theorem~\ref{thm:interp}, this positive-definite inner product is transported to $\mathcal M_n$ through evaluation at the partition vertices. We use the same notation for the norm of an AMLE and that of the corresponding partition function. In particular, it is not an integral norm over the cube or the clique partitioning polytope. Orthogonal projection for \eqref{eq:lsnorm} is the approximation problem considered below.

For clarity, the Boolean midpoint property can be seen directly. On the full uniform Boolean cube the centered square-free monomials $\prod_{a\in D}(q_a-1/2)$ are orthogonal: a coordinate occurring in exactly one of two distinct supports has zero mean and is independent of the others. Those with $|D|\le k$ span the degree-at-most-$k$ subspace. In the multilinear expansion centered at $\one/2$, the coefficient of this monomial is $\partial_D F(\one/2)$. The best degree-at-most-$k$ approximation therefore keeps just those coefficients. This is equivalent to the preservation of averaged mixed derivatives in \cite[Theorem 4.2]{HH}, because the mean of a multilinear polynomial at independent uniform binary coordinates is its value at their midpoint. We will see that the analogous statement fails for partition functions, even when the point of differentiation on the spine is allowed to vary.

The game-theoretic relevance of differentiation along
the Boolean diagonal is also apparent in the work of
Holzman, Lehrer and Linial \cite{HLL}, where semivalues
are expressed through integration of the gradient of
the multilinear extension along that diagonal, with
the Banzhaf value corresponding to its midpoint.

\subsection{Two approximation hierarchies}
Write $q^{A(Q)}=\prod_{a\in A(Q)}q_a$. For integers $k\ge0$, define
\begin{align}
 \mathcal M_{n,k}&=\operatorname{span}\{q^{A(Q)}:s(Q)\le k\},\label{eq:ADspace}\\
 \mathcal R_{n,k}&=\operatorname{span}\{q^{A(Q)}:r(Q)\le k\}.\label{eq:LRspace}
\end{align}
The first is the subspace of AMLEs of polynomial degree at most $k$, and the second is the span of monomials indexed by partitions generated by at most $k$ atoms. We call these the \emph{atomic-degree} and \emph{lattice-rank} approximation spaces, respectively. Their respective orthogonal projections are denoted by $\mathsf P^{\rm AD}_k$ and $\mathsf P^{\rm LR}_k$, and their errors by $\varepsilon_{\rm AD}(k;F)=\|F-\mathsf P^{\rm AD}_kF\|$ and $\varepsilon_{\rm LR}(k;F)=\|F-\mathsf P^{\rm LR}_kF\|$. We also consider the distinct operations of \emph{coefficient truncation}:
\begin{align*}
 \mathsf T^{\rm AD}_k F&=\sum_{s(Q)\le k}\widehat f(Q)q^{A(Q)},&
 \mathsf T^{\rm LR}_k F&=\sum_{r(Q)\le k}\widehat f(Q)q^{A(Q)}.
\end{align*}
These retain the original M\"obius coefficients of the permitted monomials; the least-squares projections are free to change them. All the indicated operators are linear. Both approximation hierarchies are increasing, and both start with the constants and then the affine functions of the pair coordinates. In the Boolean case rank equals atomic size, so there is only one hierarchy. On the partition lattice the separation is already visible at order two: a triple block is generated by two atoms but its AMLE monomial is cubic.

\begin{proposition}[Interlacing and dimensions]\label{prop:interlacing}
For every $k\ge0$,
\begin{equation}\label{eq:interlacing}
 \mathcal M_{n,k}\subseteq\mathcal R_{n,k}\subseteq\mathcal M_{n,\binom{k+1}{2}}.
\end{equation}
Consequently
\begin{equation}\label{eq:errorinterlace}
 \varepsilon_{\rm AD}\left(\binom{k+1}{2};F\right)
 \le\varepsilon_{\rm LR}(k;F)\le\varepsilon_{\rm AD}(k;F).
\end{equation}
The dimensions are the counts of the respective admissible partitions. In particular,
\[
 \dim\mathcal R_{n,k}=\sum_{j=0}^{\min(k,n-1)}\left\{\begin{matrix}n\\ n-j\end{matrix}\right\},
\]
where the braces denote Stirling numbers of the second kind. For $n\ge4$ the two dimensions at order two are
\[
 1+N+3\binom n4\quad\hbox{and}\quad 1+N+3\binom n4+\binom n3.
\]
\end{proposition}
\begin{proof}
Put $a_B=|B|-1\ge0$ for $B\in Q$. Then $\sum_B a_B=r(Q)$, and
\[
 s(Q)=\frac12\sum_B a_B(a_B+1),\qquad
 r(Q)\le s(Q)\le\frac{r(Q)(r(Q)+1)}2.
\]
The lower bound follows from $a_B^2\ge a_B$ for nonnegative integers, and the upper bound from $\sum_B a_B^2\le(\sum_B a_B)^2$. These inequalities give \eqref{eq:interlacing}, and minimizing over the nested spaces gives \eqref{eq:errorinterlace}. Distinct monomials are linearly independent, so each dimension is a count. The rank-two types are a triple and two disjoint pairs, with singleton blocks omitted. The latter have atomic size two and the former atomic size three. There are $3\binom n4$ choices of two disjoint pairs and $\binom n3$ choices of a triple. Adding the affine basis gives the last formulas.
\end{proof}

The joint dimension counts have the formal generating function
\begin{equation}\label{eq:dimensionegf}
 \sum_{n\ge0}\frac{z^n}{n!}\sum_{Q\in\Pi_n}u^{s(Q)}v^{r(Q)}
 =\exp\left(\sum_{j\ge1}\frac{z^j}{j!}u^{\binom j2}v^{j-1}\right).
\end{equation}
Here the empty partition contributes one. Indeed, for block multiplicities $m_j$ the number of labelled partitions is $n!/\prod_j(j!)^{m_j}m_j!$, and both statistics are additive over blocks. Substituting these multiplicities on the left gives a product of exponential series, which yields the right side. Summing coefficients with $u$-degree or $v$-degree at most $k$ recovers the dimensions. If $U\subseteq V$ are any two of the approximation spaces, their projections satisfy $\mathsf P_U\mathsf P_V=\mathsf P_V\mathsf P_U=\mathsf P_U$. Indeed $F-\mathsf P_VF$ is orthogonal to $U$, and $\mathsf P_V$ fixes $U$. Pythagoras gives the exact difference in squared errors:
\begin{equation}\label{eq:pythapprox}
 \|F-\mathsf P_U F\|^2-\|F-\mathsf P_V F\|^2
 =\|\mathsf P_V F-\mathsf P_U F\|^2.
\end{equation}
The two least-squares approximations coincide if and only if the residual from the smaller space is also orthogonal to the larger one. There is no corresponding requirement that their retained M\"obius coefficients agree with those of $F$.

\subsection{Atomic join redundancy and the matching sector}\label{subsec:matching}
Summing the single-block redundancy of \cite[Lemma~2.1]{R} over the blocks of $Q$ gives the atomic join redundancy
\begin{equation}\label{eq:ajr}
 \operatorname{AJR}(Q)=s(Q)-r(Q)=\sum_{B\in Q}\binom{|B|-1}{2}.
\end{equation}
The terminology refers to the difference between the total number of atoms below $Q$ and the minimum number needed to generate $Q$: a spanning tree within each block realizes the latter. Thus redundancy measures precisely the discrepancy between polynomial degree and combinatorial generation complexity. The formula shows that $\operatorname{AJR}(Q)=0$ if and only if every block has size at most two. This implies $|Q|\ge\lceil n/2\rceil$, but that inequality is not a sufficient condition for a given partition to have zero redundancy. Zero redundancy is attainable at a prescribed block count exactly when that inequality holds.

Let $\mathcal Z_n$ be the span of the monomials indexed by zero-redundancy partitions. Such partitions correspond to matchings of $K_n$, the isolated labels being singleton blocks. Therefore
\begin{equation}\label{eq:matchingdim}
 \dim\mathcal Z_n=\sum_{j=0}^{\lfloor n/2\rfloor} M_{n,j},\qquad
 M_{n,j}=\frac{n^{\underline{2j}}}{2^j j!}.
\end{equation}
To count the matchings, order $2j$ distinct labels, group consecutive positions into pairs, and divide by the $2^j$ within-pair swaps and the $j!$ permutations of pairs. These dimensions are the involution numbers, since matchings encode permutations with cycles of lengths one and two. The intersection with either order-$k$ space has dimension $\sum_{j=0}^{\min(k,\lfloor n/2\rfloor)}M_{n,j}$.

\begin{theorem}[Zero-redundancy equivalence]\label{thm:zero}
For $F=\AMLE_f$, the following are equivalent:
\begin{enumerate}
 \item $\widehat f(Q)=0$ whenever $\operatorname{AJR}(Q)>0$;
 \item $F\in\mathcal Z_n$;
 \item $\mathsf T^{\rm AD}_k F=\mathsf T^{\rm LR}_k F$ for every $k\ge0$.
\end{enumerate}
Moreover,
\begin{equation}\label{eq:zero-intersection}
 \mathcal M_{n,k}\cap\mathcal Z_n=\mathcal R_{n,k}\cap\mathcal Z_n
\end{equation}
for every $k$. The least-squares projections restricted to these common spaces coincide for any target function and any common positive-definite inner product.
\end{theorem}
\begin{proof}
The first two conditions are equivalent by independence of the monomials. On their allowed support $s(Q)=r(Q)$, so both truncations retain exactly the same terms. Conversely, if $\widehat f(Q)\ne0$ at some $Q$ with $r(Q)<s(Q)$, take $k=r(Q)$. Its coefficient survives the rank truncation but not the degree truncation, so the two polynomials cannot agree. The intersection of two coordinate subspaces in a fixed monomial basis is the span of their common basis elements. This gives \eqref{eq:zero-intersection}; uniqueness of orthogonal projection proves the last assertion.
\end{proof}
The restriction of the approximating space in the last assertion is important. A target with zero-redundancy support need not have an unrestricted projection with the same property. The explicit example in Appendix~\ref{app:matching} will show that even the unrestricted rank-two and degree-two projections of a zero-redundancy AMLE can differ.

There is also a direct differential-geometric consequence of zero redundancy. An invariant $F\in\mathcal Z_n$ has one coefficient per matching size and diagonal polynomial $\phi_f(t)=\sum_j M_{n,j}a_jt^j$. Its diagonal alone therefore determines it within this sector. Moreover $\chi_f=0$, so $v_f=0$ and $w_f=\phi_f''/(6\binom n4)$ for $n\ge4$. At any regular spine point, Theorem~\ref{thm:curv} gives $\kappa_1=-(n-3)\kappa_2$, and Corollary~\ref{cor:invariants} gives the identity
\begin{equation}\label{eq:match-curv}
 \mathcal K_f=\frac{2(N-1)}{n-3}\mathcal H_f.
\end{equation}
Indeed $\mathcal K_f=(n-2)\sqrt N\,w_f/\phi_f'$ and $\mathcal H_f=\phi_f''/((N-1)\sqrt N\,\phi_f')$, with $6\binom n4=n(n-1)(n-2)(n-3)/4$. Umbilicity in this sector is equivalent to $\phi_f''=0$ at the regular point and then the second fundamental form vanishes. Thus any nonzero bending is anisotropic. Projection outside the matching sector can destroy \eqref{eq:match-curv}, as the appendix illustrates.

\subsection{Join Gram matrices and conditional means}\label{subsec:gram}
For $Q\in\Pi_n$, let $u_Q:\Pi_n\to\mathbb R$ be the
unanimity function defined by
$u_Q(P)=\mathbf{1}_{\{Q\le P\}}$.
Its AMLE is the monomial
\[
\operatorname{AMLE}_{u_Q}(q)
=\prod_{a\in A(Q)}q_a=q^{A(Q)}.
\]
Write
\[
 b_j=\frac{B_{n-j}}{B_n}\quad(0\le j\le n),\qquad B_0=1.
\]
Only indices at most $n-1$ are needed for probabilities of joins; the extra index $n$ is convenient when a formula has a term with zero multiplier. The upper interval $[Q,\top]$ is isomorphic to
$\Pi_{|Q|}$, since every coarsening of $Q$ is obtained
by partitioning its $|Q|$ blocks.
Hence $\mathbb E[u_Q]=b_{r(Q)}$.
\begin{theorem}[Join Gram matrix]\label{thm:gram}
For the inner product \eqref{eq:lsnorm}, the Gram matrix of the zeta basis is
\begin{equation}\label{eq:gram}
 G_{Q,R}=\langle u_Q,u_R\rangle=b_{r(Q\vee R)}=\frac{B_{|Q\vee R|}}{B_n}.
\end{equation}
Let $\mathcal I\subseteq\Pi_n$ index any nonempty family of admissible monomials. The best approximation $g=\sum_{R\in\mathcal I}\beta_R u_R$ is unique and satisfies
\begin{equation}\label{eq:normal}
 \sum_{R\in\mathcal I}B_{|Q\vee R|}\beta_R=\sum_{P\ge Q} f(P)\qquad(Q\in\mathcal I).
\end{equation}
Equivalently, writing $y_Q=\mathbb E[f u_Q]$ for $Q\in\mathcal I$,
\begin{equation}\label{eq:gram-inverse}
 \beta=G_{\mathcal I,\mathcal I}^{-1}y,
 \qquad
 y=G_{\mathcal I,\Pi_n}\widehat f,
 \qquad
 \|f-g\|^2=\|f\|^2-y^{\mathsf T}G_{\mathcal I,\mathcal I}^{-1}y.
\end{equation}
\end{theorem}
\begin{proof}
The identity $u_Q u_R=u_{Q\vee R}$ holds pointwise on partition vertices: $P$ lies above both $Q$ and $R$ if and only if it lies above their join. Counting coarsenings gives \eqref{eq:gram}. The basis functions are independent by Theorem~\ref{thm:interp}; consequently the Gram matrix and each principal submatrix are positive definite. Orthogonality of $f-g$ to every $u_Q$ with $Q\in\mathcal I$ is necessary and sufficient for minimization, by expanding the squared norm of $f-g+h$ for $h$ in the subspace. This gives \eqref{eq:normal} and the first formula of \eqref{eq:gram-inverse}. Since $f=\sum_R\widehat f(R)u_R$, the second follows by linearity. Finally $\|g\|^2=\beta^{\mathsf T}G_{\mathcal I,\mathcal I}\beta=\beta^{\mathsf T}y$ and $\|f-g\|^2=\|f\|^2-\|g\|^2$ by orthogonality.
\end{proof}

This also identifies the analogue of the averaged conditions in the Boolean theory. Define the conditional mean on the upper interval
\[
 L_Q(f)=\frac{1}{B_{|Q|}}\sum_{P\ge Q} f(P).
\]
Equation~\eqref{eq:normal} says exactly that $L_Q(g)=L_Q(f)$ for every permitted $Q$. For a lower ideal $\mathcal I$ (in particular, either truncation family) this is equivalent to preservation of the lower M\"obius differences of these means,
\begin{equation}\label{eq:conditionaldiff}
 \Delta_Q(f)=\sum_{R\le Q}\mu(R,Q)L_R(f),\qquad Q\in\mathcal I.
\end{equation}
Indeed $L_Q=\sum_{R\le Q}\Delta_R$ by ordinary M\"obius inversion, and all the indices on the right belong to $\mathcal I$. On the uniform Boolean cube the same construction at a subset $D$ gives $\Delta_D(f)=2^{-|D|}\partial_D F(\one/2)$. To see this, condition the variables in $R\subseteq D$ to equal one and leave all others uniform. Multilinearity evaluates their conditional mean by setting the remaining variables to $1/2$. The alternating sum over $R\subseteq D$ is then the mixed finite difference with step $1/2$ in precisely the coordinates in $D$, which equals $(1/2)^{|D|}\partial_D F(\one/2)$. For partition functions, \eqref{eq:conditionaldiff} is a lattice-indexed difference of conditional means; it is not asserted to be an ordinary mixed derivative at a single point.

In particular, for a singleton $D=\{i\}$, twice the
Boolean conditional-mean difference $\Delta_{\{i\}}(f)$
is the Banzhaf value of player $i$; see \cite{HLL}
for the differential treatment of Banzhaf values
and other semivalues.

\subsection{Explicit optimal affine approximation}\label{subsec:affine}
Assume $n\ge3$, and let $x_a(P)=u_a(P)$ for $a\in E_n$. Write $p=b_1$, $h=b_2$, $X=(x_a)_{a\in E_n}$, and
\begin{equation}\label{eq:cov-eig}
 C=\operatorname{Cov}(X),\qquad
 \lambda_\perp=p-h,\qquad \lambda_\parallel=p-h+N(h-p^2).
\end{equation}
Here $\lambda_\perp$ and $\lambda_\parallel$ denote
covariance eigenvalues (not to be confused with
integer partition types).
For a function $f$ define $d_a(f)=\operatorname{Cov}(f,x_a)$ and $\bar d(f)=N^{-1}\sum_a d_a(f)$. The covariance matrix has a simpler structure than the Hessian of an invariant AMLE: distinct atoms, whether overlapping or disjoint, have joins of rank two. This makes their joint second moments equal even though their second derivatives need not agree.
\begin{theorem}[Affine approximation]\label{thm:affine}
The two order-one projections coincide. Their common AMLE is $\beta_0+\sum_a\beta_a q_a$, where
\begin{align}
 \beta_a&=\frac{\bar d(f)}{\lambda_\parallel}
       +\frac{d_a(f)-\bar d(f)}{\lambda_\perp},\label{eq:affinecoef}\\
 \beta_0&=\mathbb E f-p\sum_a\beta_a.\label{eq:affineintercept}
\end{align}
Both denominators are positive. The squared error is
\begin{equation}\label{eq:affineerr}
 \operatorname{Var}(f)-\frac{N\bar d(f)^2}{\lambda_\parallel}
 -\frac{\sum_a(d_a(f)-\bar d(f))^2}{\lambda_\perp}.
\end{equation}
\end{theorem}
\begin{proof}
For each atom, $\mathbb E x_a=p$ and $\mathbb E x_a^2=p$, while for distinct atoms $\mathbb E[x_ax_b]=h$ by \eqref{eq:gram}. Thus
\[
 C=(p-h)I+(h-p^2)J_N.
\]
The mean and centered normal equations are $\beta_0=\mathbb E f-p\sum_a\beta_a$ and $C\beta=d(f)$. The covariance matrix is positive definite: a linear combination of the $x_a$ with zero variance is constant on all partition vertices, and evaluation at the finest partition and then at every atom forces each coefficient to be zero. Decompose $d(f)$ into its constant and zero-sum parts. The action of $C$ on those subspaces is by $\lambda_\parallel$ and $\lambda_\perp$, respectively; these are therefore positive and inversion gives \eqref{eq:affinecoef}. (Here $N>1$.) The squared projection norm of the centered target onto the span of the centered atoms is $d(f)^{\mathsf T}C^{-1}d(f)$, and orthogonality to the constant accounts for the mean. This gives \eqref{eq:affineerr}.
\end{proof}
For $n=2$ the affine space is already the whole AMLE space, and for $n=1$ all functions are constant. The same normal equations with a single coefficient handle $n=2$ without introducing a zero-sum eigenvalue.

\begin{corollary}[Affine approximation of a basic monomial]\label{cor:affinemono}
Let $f=u_R$, $j=r(R)$ and $m=s(R)$. Put
\[
 \delta_j=b_j-b_{j+1},\qquad
 D_R=b_{j+1}-p b_j+\frac{m}{N}\delta_j.
\]
Then the slope coefficient of every atom $a$ is
\begin{equation}\label{eq:monoslope}
 \beta_a=\frac{D_R}{\lambda_\parallel}
  +\frac{\delta_j}{\lambda_\perp}\left(x_a(R)-\frac mN\right),
 \qquad
 \beta_0=b_j-\frac{pND_R}{\lambda_\parallel}.
\end{equation}
\end{corollary}
\begin{proof}
If $a\le R$, the join $a\vee R$ is $R$. Otherwise the pair $a$ merges two distinct blocks of $R$, increasing rank by one. Equation~\eqref{eq:gram} gives
\[
 d_a(u_R)=b_{j+1}-p b_j+\delta_j x_a(R),\quad \bar d(u_R)=D_R.
\]
When $R=\top$ there is no atom outside $R$, and the expression still holds since the terms combine to $b_j-pb_j$. Substitution in Theorem~\ref{thm:affine} proves the assertion.
\end{proof}
Thus one may approximate an arbitrary AMLE by approximating each of its basic monomials and using linearity, as in the Boolean framework. Unlike independent Boolean coordinates, an atom outside the support of a basic monomial can receive a nonzero slope. For instance, for $n=4$ and $R=12|34$, with singleton blocks omitted throughout, $p=1/3$, $h=2/15$, $b_3=1/15$, and \eqref{eq:monoslope} gives
\[
 q_{12}q_{34}\ \longmapsto\ -\frac{2}{15}+\frac{16}{45}(q_{12}+q_{34})
 +\frac{1}{45}(q_{13}+q_{14}+q_{23}+q_{24}).
\]
This example also shows why the AMLE approximation cannot generally be obtained by keeping only the variables that occur in the input monomial.

If $f$ is relabelling-invariant, all $d_a(f)$ are equal. Since $s=\sum_a x_a$, the best affine approximation then has the simple partition-value form
\begin{equation}\label{eq:invariantlinear}
 g=\mathbb E f+\frac{\operatorname{Cov}(f,s)}{\operatorname{Var}(s)}(s-\mathbb E s),
 \quad \mathbb E s=Np,\quad \operatorname{Var}(s)=N\lambda_\parallel.
\end{equation}
For completeness, one may impose agreement at the two endpoint partitions as in the constrained Boolean approximation problem of \cite{HH}. For $n\ge2$ these constraints are $\beta_0=f(\bot)$ and $\sum_a\beta_a=L$, with $L=f(\top)-f(\bot)$. For $n\ge3$ the unique optimal slopes under these constraints are
\begin{equation}\label{eq:constrainedaffine}
 \beta_a=\frac{L}{N}+\frac{d_a(f)-\bar d(f)}{\lambda_\perp}.
\end{equation}
Indeed write $\beta=(L/N)\one+\xi$ with $\sum_a\xi_a=0$. The variable part of the mean-square objective is $\lambda_\perp\|\xi\|_2^2-2\xi^{\mathsf T}d(f)$: the constant intercept and the common slope contribute only constant-vector terms to the linear coefficient on $\xi$. Minimizing this quadratic on the zero-sum space gives \eqref{eq:constrainedaffine}. No endpoint constraint is imposed elsewhere in the paper.

\subsection{Quadratic and rank-two approximations for arbitrary functions}\label{subsec:quad}
The first genuinely different least-squares problems occur at order two. Let $\mathcal D$ be the set of rank-two partitions consisting of two disjoint pairs, and $\mathcal T$ the set of rank-two partitions consisting of a triple (with singleton blocks understood). Assume $n\ge4$ in this and the following subsection. The additional indices beyond the affine space are $\mathcal D$ for degree two and $\mathcal D\cup\mathcal T$ for rank two.

We give a reduced system with explicit coefficients, eliminating the entire affine part before solving for the new terms. Let $\mathsf P_1$ denote the common affine projection, and, for $Q\in\mathcal D\cup\mathcal T$, set
\[
 H_Q=u_Q-\mathsf P_1 u_Q,\qquad s_Q=s(Q),\qquad
 \zeta=b_2-b_3,\quad \eta=b_3-pb_2,\quad m_Q=\eta+\frac{\zeta s_Q}{N}.
\]
Thus $H_Q$ is orthogonal to the affine space. Equation~\eqref{eq:monoslope} gives the following explicit covariance data for rank-two terms:
\begin{equation}\label{eq:rank2cov}
 d(u_Q)=\eta\one+\zeta x(Q),\qquad \bar d(u_Q)=m_Q.
\end{equation}
\begin{theorem}[Residual join kernel at order two]\label{thm:reskernel}
For $Q,R\in\mathcal D\cup\mathcal T$, define
\begin{align}
 K_{Q,R}={}&b_{r(Q\vee R)}-b_2^2-\frac{N m_Qm_R}{\lambda_\parallel}\notag\\
 &-\frac{\zeta^2}{\lambda_\perp}
 \left(s(Q\wedge R)-\frac{s_Qs_R}{N}\right).\label{eq:reskernel}
\end{align}
For an arbitrary target $f$, put
\begin{equation}\label{eq:resrhs}
 z_Q=\operatorname{Cov}(f,u_Q)-\frac{N\bar d(f)m_Q}{\lambda_\parallel}
 -\frac{\zeta}{\lambda_\perp}\sum_{a\in A(Q)}(d_a(f)-\bar d(f)).
\end{equation}
For $\mathcal I=\mathcal D$ or $\mathcal D\cup\mathcal T$, the optimal approximation is
\begin{equation}\label{eq:resprojection}
 g=\mathsf P_1 f+\sum_{Q\in\mathcal I}\gamma_Q H_Q,
 \qquad \gamma=K_{\mathcal I,\mathcal I}^{-1}z_{\mathcal I},
\end{equation}
and its squared error is
\begin{equation}\label{eq:reserror}
 \|f-\mathsf P_1f\|^2-z_{\mathcal I}^{\mathsf T}K_{\mathcal I,\mathcal I}^{-1}z_{\mathcal I}.
\end{equation}
Here $K$ and all its nonempty principal submatrices are positive definite. All expressions are in terms of joins, meets, Bell numbers, and inner products with the input function.
\end{theorem}
\begin{proof}
The centered part of $\mathsf P_1u_Q$ has slope vector $C^{-1}d(u_Q)$, so
\[
 \langle H_Q,H_R\rangle=\operatorname{Cov}(u_Q,u_R)-d(u_Q)^{\mathsf T}C^{-1}d(u_R).
\]
The first term is $b_{r(Q\vee R)}-b_2^2$. Decompose the two covariance vectors using \eqref{eq:rank2cov} into $m_Q\one$ and $\zeta(x(Q)-s_Q\one/N)$, and the analogous parts for $R$. The inverse covariance matrix acts by the reciprocals in \eqref{eq:cov-eig}. Since $A(Q)\cap A(R)=A(Q\wedge R)$, the scalar product of the two centered incidence vectors is $s(Q\wedge R)-s_Qs_R/N$. This gives \eqref{eq:reskernel}. The same decomposition for $\langle f,H_Q\rangle$ gives \eqref{eq:resrhs}.

If $\sum_Q c_QH_Q=0$, then $\sum_Qc_Qu_Q$ is an affine function, which is impossible for a nonzero vector of coefficients by independence of the entire zeta basis. Hence the residual Gram matrix is positive definite. The chosen order-two space is the orthogonal direct sum of the affine space and the span of the indicated $H_Q$. The projection onto the second summand solves the reduced normal equations; its squared norm is $z_{\mathcal I}^{\mathsf T}K_{\mathcal I,\mathcal I}^{-1}z_{\mathcal I}$. Pythagoras gives \eqref{eq:resprojection} and \eqref{eq:reserror}.
\end{proof}
The comparison between the two approximations can itself be expressed with a smaller system. Partition $K$ into its $\mathcal D,\mathcal T$ blocks. Eliminating the $\mathcal D$ coefficients from the full normal equations gives the positive-definite Schur complement
\[
 S_{\mathcal T}=K_{\mathcal T,\mathcal T}-K_{\mathcal T,\mathcal D}
 K_{\mathcal D,\mathcal D}^{-1}K_{\mathcal D,\mathcal T},\qquad
 z_*=z_{\mathcal T}-K_{\mathcal T,\mathcal D}K_{\mathcal D,\mathcal D}^{-1}z_{\mathcal D}.
\]
Indeed this is the Gram matrix of the triple residuals after also projecting away the span of the pair-matching residuals, and they remain independent by the same zeta-basis argument. Their correlations with the degree-two residual are $z_*$. Thus the gain in squared error from passing to the rank-two space is exactly $z_*^{\mathsf T}S_{\mathcal T}^{-1}z_*$, and equality of the approximations is equivalent to $z_*=0$. This is an analytical formula for arbitrary functions, although it still involves an inverse on the indicated family of rank-two indices. For invariant functions the remaining systems can be solved in closed scalar form, as follows.

\subsection{Closed quadratic and rank-two formulas under symmetry}\label{subsec:invquad}
Relabelling acts orthogonally for the norm \eqref{eq:lsnorm}. Since each approximation space is invariant under that action, uniqueness of projection implies that the optimal approximant of an invariant function is invariant. Equivalently, the coefficients are constant on relabelling orbits. This holds at every truncation order, reducing the corresponding normal equations to one orbit-sum monomial per admissible type.

At order two put
\begin{align*}
 D(P)&=\sum_{Q\in\mathcal D}u_Q(P)=\binom{s(P)}2-3c_3(P),\\
 T(P)&=\sum_{Q\in\mathcal T}u_Q(P)=c_3(P).
\end{align*}
The formula for $D$ follows by subtracting overlapping pairs of edges from all unordered pairs in $A(P)$, as in Theorem~\ref{thm:twopoly}. Write $d_n=3\binom n4$, $t_n=\binom n3$ for the cardinalities of the two index families. Thus the invariant atomic-degree-two space is spanned, on partition vertices, by $1,s,D$; the invariant rank-two space adds $T$. To express the scalar coefficients, remove the affine component of each statistic:
\begin{align}
 D_\perp&=D-\mathbb E D-\frac{\operatorname{Cov}(D,s)}{\operatorname{Var}(s)}(s-\mathbb E s),\label{eq:dperp}\\
 T_\perp&=T-\mathbb E T-\frac{\operatorname{Cov}(T,s)}{\operatorname{Var}(s)}(s-\mathbb E s).\label{eq:tperp}
\end{align}
They are both orthogonal to $1,s$. Because the statistics are invariant, these are also their residuals from the full affine space. Set
\[
 a=\mathbb E D_\perp^2,\quad b=\mathbb E[D_\perp T_\perp],\quad c=\mathbb E T_\perp^2,
 \qquad u=\mathbb E[fD_\perp],\quad v=\mathbb E[fT_\perp].
\]
The letters in this display are local to the present approximation formulas and do not denote the pair-coordinate Hessian coefficients of Section~6.
\begin{theorem}[Invariant order-two approximations]\label{thm:invquad}
For invariant $f$ and $n\ge4$, write $g_1=\mathsf P_1 f$ as in \eqref{eq:invariantlinear}. Then
\begin{align}
 g_{\rm AD}&=g_1+\frac{u}{a}D_\perp,\label{eq:invAD}\\
 g_{\rm LR}&=g_1+\frac{cu-bv}{ac-b^2}D_\perp+\frac{av-bu}{ac-b^2}T_\perp.\label{eq:invLR}
\end{align}
Here $a>0$, $ac-b^2>0$. In particular,
\begin{equation}\label{eq:invgain}
 \varepsilon_{\rm AD}(2;F)^2-\varepsilon_{\rm LR}(2;F)^2
 =\frac{(v-bu/a)^2}{c-b^2/a}.
\end{equation}
The two approximants coincide if and only if $av=bu$.
\end{theorem}
\begin{proof}
The four invariant functions $1,s,D,T$ are independent: they are sums over four disjoint families of zeta-basis elements, and the families are nonempty for $n\ge4$. Hence $D_\perp,T_\perp$ are independent, with positive-definite two-by-two Gram matrix. The orthogonal direct sums above give the one- and two-dimensional normal equations. Inverting them gives \eqref{eq:invAD} and \eqref{eq:invLR}. Alternatively remove from $T_\perp$ its projection onto $D_\perp$ to get $T_\perp-(b/a)D_\perp$. Its squared norm is $c-b^2/a$, and its correlation with $f$ is $v-bu/a$. The rank-two approximation adds precisely the projection onto this one-dimensional space, so \eqref{eq:pythapprox} gives \eqref{eq:invgain} and the equality condition.
\end{proof}

It remains to express the moments used here without enumerating partitions. The following formulas do so in terms of five successive Bell numbers. Define the constants
\[
 U_{DD}=2\binom{n-2}{2},\qquad U_{DT}=2n-4,\qquad U_{TT}=3(n-3).
\]
\begin{proposition}[Bell-number moments for invariant order-two approximation]\label{prop:quadmoment}
For $n\ge4$,
\begin{align}
 \mathbb E D&=d_n b_2,&\mathbb E T&=t_n b_2,\label{eq:quadmean}\\
 \operatorname{Cov}(s,D)&=d_n\big[N\eta+2\zeta\big],&
 \operatorname{Cov}(s,T)&=t_n\big[N\eta+3\zeta\big],\label{eq:quadcov}
\end{align}
where $\eta,\zeta$ are as in \eqref{eq:rank2cov}. Moreover
\begin{align}
 \mathbb E D^2&=d_n\big[b_2+U_{DD}b_3+(d_n-1-U_{DD})b_4\big],\label{eq:D2}\\
 \mathbb E DT&=d_n\big[U_{DT}b_3+(t_n-U_{DT})b_4\big],\label{eq:DT}\\
 \mathbb E T^2&=t_n\big[b_2+U_{TT}b_3+(t_n-1-U_{TT})b_4\big].\label{eq:T2}
\end{align}
Together with $\mathbb E s=Np$ and $\operatorname{Var}(s)=N\lambda_\parallel$, these determine $a,b,c$ in Theorem~\ref{thm:invquad} explicitly.
\end{proposition}
\begin{proof}
The mean formulas follow from $\mathbb E u_Q=b_2$ for every rank-two $Q$, and the covariance formulas from summing \eqref{eq:rank2cov} over the atoms and over the indicated rank-two types.

For the remaining moments consider ordered pairs of rank-two partitions $Q,R$. The rank of $Q\vee R$ belongs to $\{2,3,4\}$: it is at least two, and spanning forests of $Q$ and $R$ together use at most four edges and generate their join. Rank two occurs exactly when $Q=R$. Rank three occurs exactly when $Q\vee R$ is a cover of $Q$. Such an $R\ne Q$ lies below a unique such cover, namely its join with $Q$. Conversely, for a cover $W$ of $Q$, every rank-two $R\le W$ other than $Q$ has join $W$ with $Q$: the join is at most $W$, is strictly above $Q$, and $W$ covers $Q$. Thus we can count rank-three joins by summing $D(W)$ or $T(W)$ over covers, subtracting the occurrence of $Q$ when it has the required type.

If $Q\in\mathcal D$, write $\ell=n-4$. Its covers have the following nonsingleton block lists, with their counts and statistics:
\[
\begin{array}{c|c|cc}
 W&\text{number of covers}&D(W)&T(W)\\ \hline
 4&1&3&4\\
 3,2&2\ell&3&1\\
 2,2,2&\binom{\ell}{2}&3&0
\end{array}
\]
The rows come from merging its two pairs, one pair and one singleton, or two singleton blocks. Each cover contributes $D(W)-1=2$ possible $R\in\mathcal D$. There are $\binom{n-2}{2}$ covers in total, so the number is $U_{DD}$. For $R\in\mathcal T$ the total is $4+2\ell=U_{DT}$. If $Q\in\mathcal T$, its covers merge its triple with one singleton (there are $n-3$ choices, yielding type $4$), or merge two singletons (yielding type $3,2$). For $R\in\mathcal T$ the first kind contributes $4-1=3$ each and the second $1-1=0$ each, giving $U_{TT}$. These counts, and the rank-two diagonal, account for all joins of rank less than four. Every remaining pair has rank-four join. In $n=4$ there are no such remaining pairs, so the formal $b_4$ term has coefficient zero.

Finally expand $D^2,DT,T^2$ as sums of products $u_Qu_R$, and use \eqref{eq:gram} with the rank counts just obtained. The three displayed formulas follow. To obtain the residual covariances subtract the products of the means and the covariance corrections from \eqref{eq:dperp}--\eqref{eq:tperp}; for instance,
\begin{align*}
 a&=\mathbb E D^2-(\mathbb E D)^2-\frac{\operatorname{Cov}(D,s)^2}{\operatorname{Var}(s)},\\
 b&=\mathbb E DT-\mathbb E D\,\mathbb E T
       -\frac{\operatorname{Cov}(D,s)\operatorname{Cov}(T,s)}{\operatorname{Var}(s)},\\
 c&=\mathbb E T^2-(\mathbb E T)^2-\frac{\operatorname{Cov}(T,s)^2}{\operatorname{Var}(s)}.
\end{align*}
This completes the scalar reduction.
\end{proof}
For $n=3$ there is no disjoint pair of edges, so the degree-two space equals the affine space and the rank-two space is the whole AMLE space. The formulas above have deliberately been restricted to the range with both additional orbit sums present. For larger orders, the general Gram formula and orbit reduction remain valid; no closed inverse formula at every order is asserted.

\subsection{Differential preservation and its obstruction}\label{subsec:diffapprox}
The conditional-mean preservation of \eqref{eq:normal} is exact, but the Boolean preservation of mixed derivatives at the midpoint does not carry over to AMLEs. We first give a small example and then a universal obstruction to replacing the midpoint by another open spine point.
\begin{example}[Failure at the spine midpoint]\label{ex:midpoint}
For $n=3$ take $f=u_\top$. Its AMLE is $F(q)=q_{12}q_{13}q_{23}$. Under the uniform measure on the five partitions, $p=2/5$, $h=1/5$ and $d_a(f)=3/25$ for every atom. Thus $\lambda_\parallel=8/25$ and Theorem~\ref{thm:affine} gives
\[
 G(q)=-\frac14+\frac38(q_{12}+q_{13}+q_{23}).
\]
At the midpoint $\partial_{12}F(\one/2)=1/4$ whereas $\partial_{12}G(\one/2)=3/8$. The equality of averaged Boolean derivatives has no such direct counterpart here. In fact there is no open spine point at which both $F$ and $G$ have equal value and equal first derivative: gradient equality would require $t^2=3/8$, and value equality would then give $t=1/3$, a contradiction.
\end{example}
\begin{theorem}[No universal first-derivative preservation point]\label{thm:nopoint}
For every $n\ge4$, there is no $t\in(0,1)$ at which the uniform-partition affine projection preserves the full gradient of every AMLE.
\end{theorem}
\begin{proof}
Take basic monomials indexed by two rank-two partitions: a matching of two pairs and a triple. They have atomic sizes $m=2$ and $m=3$, respectively. Both have an atom inside and an atom outside their supports. For either such monomial, subtract the outside slope from an inside slope of its affine approximant. By \eqref{eq:monoslope} the difference is the same constant $(b_2-b_3)/\lambda_\perp$. On the other hand, the difference between the corresponding partial derivatives of the original monomial at $t\one$ is $t^{m-1}$, since inside derivatives equal that number and outside derivatives vanish. Universal preservation would require $t=t^2$ on the open interval, which is impossible.
\end{proof}
The following strengthening settles the invariant case as well.
\begin{theorem}[No universal invariant gradient preservation point]\label{thm:nopoint-invariant}
For every $n\ge4$ there is no $t\in(0,1)$ at which uniform-partition affine projection preserves the gradient of every relabelling-invariant AMLE. Three invariant AMLEs suffice to witness the failure.
\end{theorem}
\begin{proof}
Put $N=\binom n2$, let $P$ be uniform on the $B_n$ labelled partitions, and let $A(P)$ be its set of within-block pairs. Write $s(P)=|A(P)|$. The vertex $x(P)$ of the clique partitioning polytope
associated with $P$ has pair coordinates $q_e=\mathbf 1_{\{e\in A(P)\}}$. Thus $\mathbb E s=Np$ with $p=B_{n-1}/B_n$, by identifying a prescribed pair. Let $V=\operatorname{Var}(s)>0$.

For an invariant target the unique optimal affine fit is invariant by symmetry.
It has the form $a+b\sum_e q_e$ with $b=\operatorname{Cov}(f,s)/V$ by the scalar normal equations. Indeed the constant and pair coordinates are linearly independent as functions on the vertices by evaluation at the finest partition and at the atoms. The derivative of the fit on the spine is $Nb$. Equality of gradients forces equality of diagonal derivatives.

Take $F_0=\prod_e q_e$. For $i=1,2$ let $F_i$ be the uniform average of the monomials $\prod_{e\in A(Q)}q_e$ over all two-block partitions $Q$ of type $(i,n-i)$. Put $k_i=i(n-i)$ and $m_i=N-k_i$. The diagonal polynomials are $t^N$ and $t^{m_i}$. On partition vertices the first target is the indicator of the top. For $i=1,2$ each monomial in $F_i$ indicates the two coarsenings $Q$ and the top, of sizes $m_i$ and $N$. Hence for the vertex values $f_i$,
\[
 B_n\operatorname{Cov}(f_0,s)=N(1-p),\qquad
 B_n\operatorname{Cov}(f_i,s)=m_i+N(1-2p).
\]
Divide each putative identity $m_i t^{m_i-1}=N\operatorname{Cov}(f_i,s)/V$ by its counterpart for $F_0$. With $y=1/t>1$ and $c=(1-2p)/(1-p)$ we obtain
\[
 y^{k_i}=\frac{m_i+N(1-2p)}{m_i(1-p)}
         =2+\frac{c k_i}{N-k_i},\qquad i=1,2 .
\]
As $0<k_1=n-1<k_2=2(n-2)<N$, strict convexity of $x\mapsto y^x$ forces its secant slopes from zero to increase. Thus
\[
 \frac1{k_1}+\frac{c}{N-k_1}
 <\frac1{k_2}+\frac{c}{N-k_2}
 \quad\Longrightarrow\quad
 c>\frac{(N-k_1)(N-k_2)}{k_1 k_2}=\frac{n^2-5n+8}{8}.
\]
For $n\ge5$ the right side is at least one, whereas $c=1-p/(1-p)<1$.
For $n=4$ we have $p=5/15$ and both sides of the required strict inequality are $1/2$. This gives the contradiction in every case.
\end{proof}

\subsection{Approximation and curvature on the spine}\label{subsec:stability}
The least-squares objective controls vertex values, not the derivatives of the continuous extension directly. Nevertheless a quantitative implication for the curvature is available at fixed $n$, on any closed interval of regular spine points separated from the endpoints. This also makes explicit why regularity of the defining polynomial matters in the approximation problem.

Let $G^{\rm all}$ be the full Gram matrix \eqref{eq:gram}. In this subsection $F=\AMLE_f$ and $G=\AMLE_g$ are invariant AMLEs, where $g$ can be any approximant, and set $\epsilon=\|f-g\|$. For $t\in(0,1)$ let $\ell_1(t),\ell_2(t),\ell_\Psi(t)$ be the column vectors, indexed by all partitions $Q$, with entries
\begin{align*}
 \ell_{1,Q}(t)&=s(Q)t^{s(Q)-1},\\
 \ell_{2,Q}(t)&=s(Q)(s(Q)-1)t^{s(Q)-2},\\
 \ell_{\Psi,Q}(t)&=\frac{n+1}{4\binom n4}
 \left[c_3(Q)-\frac{2s(Q)(s(Q)-1)}{3(n+1)}\right]t^{s(Q)-2}.
\end{align*}
The last vector is for $n\ge4$. Each entry is interpreted as zero when its multiplicative coefficient vanishes, and these vectors extend polynomially to the closed interval. Their pairings with the M\"obius coefficients of an invariant function give $\phi'$, $\phi''$ and $\Psi$, respectively, by \eqref{eq:psi}. For a compact interval $I\subset(0,1)$ define
\begin{equation}\label{eq:dualc}
 C_j(I)=\max_{t\in I}\sqrt{\ell_j(t)^{\mathsf T}(G^{\rm all})^{-1}\ell_j(t)},
 \qquad j=1,2,\Psi.
\end{equation}
These are finite constants depending only on $n,I$. They are dual-norm bounds on the full AMLE space, which also apply on the invariant subspace.
\begin{proposition}[Curvature stability away from singular levels]\label{prop:curvapprox}
Suppose $n\ge4$, $I\subset(0,1)$ is a compact interval, and $|\phi_f'|\ge\delta>0$ on $I$. If $\epsilon C_1(I)<\delta/2$, the approximant $G$ is regular on $I$ as well. Write $M_2=\max_I|\phi_f''|$ and $M_\Psi=\max_I|\Psi_f|$. Then, with the $C_j$ taken on $I$,
\begin{align}
 \max_I|\mathcal H_f-\mathcal H_g|
 &\le\frac{2\epsilon}{(N-1)\sqrt N}
 \left(\frac{C_2}{\delta}+\frac{M_2C_1}{\delta^2}\right),\label{eq:Hstable}\\
 \max_I|\mathcal K_f-\mathcal K_g|
 &\le2\epsilon(n-2)\sqrt N
 \left(\frac{C_\Psi}{\delta}+\frac{M_\Psi C_1}{\delta^2}\right).\label{eq:Kstable}
\end{align}
In particular convergence in vertex norm of invariant AMLEs to a function regular on $I$ implies uniform convergence of their mean curvatures, signed anisotropies, principal curvatures and bending variances there.
\end{proposition}
\begin{proof}
Put $e=\widehat f-\widehat g$. By Theorem~\ref{thm:gram}, $\epsilon^2=e^{\mathsf T}G^{\rm all}e$. For any column $\ell$, Cauchy--Schwarz in the positive-definite Gram inner product gives
\[
 |\ell^{\mathsf T}e|\le\sqrt{\ell^{\mathsf T}(G^{\rm all})^{-1}\ell}\,\epsilon.
\]
In particular the differences of $\phi'$, $\phi''$, and $\Psi$ are bounded on $I$ by $\epsilon C_1$, $\epsilon C_2$, and $\epsilon C_\Psi$. The first bound implies $|\phi_g'|\ge\delta/2$. For any numerator functions $A_f,A_g$, with $|A_f|\le M$ and $|A_g-A_f|\le\epsilon C_A$, we have
\[
\left|\frac{A_g}{\phi_g'}-\frac{A_f}{\phi_f'}\right|
\le
\frac{|A_g-A_f|}{|\phi_g'|}
+\frac{|A_f|\,|\phi_f'-\phi_g'|}{|\phi_g'\phi_f'|}
\le
2\epsilon\left(\frac{C_A}{\delta}
+\frac{MC_1}{\delta^2}\right).
\]
Apply this first with $A_f=\phi_f''$, then with $A_f=\Psi_f$, and use \eqref{eq:mean} and \eqref{eq:anis}. Finally the two principal curvatures are $\mathcal H+(d_2/(N-1))\mathcal K$ and $\mathcal H-(d_1/(N-1))\mathcal K$, respectively, and the variance is given by \eqref{eq:var}. These expressions imply the remaining convergence assertions.
\end{proof}
This stability result is finite-dimensional. It does not assert that the constants remain bounded as $n$ increases, nor that the best vertex-norm approximant is the best approximation in a curvature-based norm. The matching example in the appendix illustrates the distinct roles of vertex error and curvature identities. The explicit reduction to two polynomials also suggests an alternative constrained approximation problem in which prescribed spine data or curvature statistics are required to be retained; we do not develop a separate optimization theory for such constraints here.

\section{Concluding perspective}
The atomic representation has two complementary roles. It gives the partition lattice a specific Euclidean polyhedral geometry in which block mergers have unequal lengths, and it gives partition functions a canonical multilinear interpolation. The diagonal spine links these perspectives without identifying their curvatures: on the minimum-transitive space it carries a short spherical obstruction, while for a regular invariant AMLE it is the locus of an explicit transverse shape operator.

The distinction between pair-coordinate and rank-coordinate lengths is decisive for the CAT(0) classification. In the smooth setting the distinction between atomic size and the triple moment is equally decisive: the same diagonal polynomial can support different transverse curvatures. The hierarchy of higher jets reveals a further connection between differential information and weighted block moments.

Approximation adds another consequence of the difference between rank and atomic size. The two truncation hierarchies are interlaced but are identical on matching-supported coefficient truncations. The join Gram matrix supplies exact conditional-mean preservation and closed affine formulas; at order two the meet enters naturally after removing the affine part. The Bell-number formulas for the invariant second moments reduce the first genuinely distinct approximation problems to scalar regression coefficients. The matching example demonstrates why orthogonal projection must be distinguished from deletion of M\"obius coefficients, and why improving a vertex-norm approximation need not preserve a curvature identity.

Several questions remain especially natural. Does the full product-transitive region with intrinsic Euclidean pair-coordinate lengths satisfy any sharp nonpositive-curvature classification? And what is the exact weighted interpolation degree needed to reconstruct arbitrary invariant partition functions on their atomic-size fibres? The first concerns a metric different from the logarithmic metric considered here; the second is a combinatorial reconstruction problem rather than an assertion about global isoparametric hypersurfaces. In approximation theory, the higher-order join Gram matrices and the possible dimension dependence of the curvature stability constants offer additional problems. It would also be useful to characterize partition measures and approximation spaces with stronger differential-preservation properties.

\paragraph{Acknowledgments.}
ChatGPT (OpenAI) served as mathematical interlocutor in the analytical development and drafting of this work, and assisted in preparing the supplementary Python implementation and documentation. Codex contributed to the preliminary exploration and independent checking of the CAT(0) obstruction and spherical systole, and to the proof of Theorem~\ref{thm:nopoint-invariant}. The approximation theory and the rational six-label example in the appendix are derived analytically. The author retains full responsibility for the scientific direction of the investigation, the mathematical statements and proofs, the references, and the final text.

\appendix
\section{Computational illustrations in the zero-redundancy sector}\label{app:matching}
The following six-label example illustrates the distinction between coefficient truncation, least-squares approximation with zero-redundancy support, and unrestricted least-squares approximation. It also shows how an additional positive-redundancy term affects the spine curvature. All computations are reductions of the preceding formulas to integer counts and rational arithmetic.

\subsection{The target and its orbit values}
For $n=6$ define the orbit-sum polynomial
\[
 M_j(q)=\sum_{\substack{A\subseteq E_6\, :\, A\text{ is a matching}\\ |A|=j}}q^A,
 \qquad j=0,1,2,3,
\]
where $q^A=\prod_{a\in A}q_a$. Equation~\eqref{eq:matchingdim} gives the numbers of terms $1,15,45,15$, respectively, so the full zero-redundancy space has dimension $76$ and its invariant subspace dimension four. We take as target
\begin{equation}\label{eq:apptarget}
 F(q)=M_3(q),\qquad f(P)=F(x(P)).
\end{equation}
Its M\"obius coefficients are one at the perfect-matchings type $2^3$ and zero elsewhere; thus $F\in\mathcal Z_6$. The partition value $f(P)$ is the number of perfect matchings using only within-block edges. It vanishes when some block size is odd. Otherwise, each block of even size $2a$ must be matched internally and offers $(2a)!/(2^a a!)$ choices. Their product is $f(P)$.

We record the complete table of invariant data. The orbit sizes use the multiplicity formula of Section~7. The column $D$ is the number of disjoint within-block edge pairs, and $T$ the number of within-block triples, as in Subsection~\ref{subsec:invquad}. Thus every entry is obtained from the block sizes, without enumerating the labelled partitions.
\begin{center}
\begin{tabular}{c|r|rrrr}
 type $\lambda$&$o_\lambda$&$s$&$D$&$T$&$f$\\\hline
 $1^6$&1&0&0&0&0\\
 $2,1^4$&15&1&0&0&0\\
 $2^2,1^2$&45&2&1&0&0\\
 $2^3$&15&3&3&0&1\\
 $3,1^3$&20&3&0&1&0\\
 $3,2,1$&60&4&3&1&0\\
 $3^2$&10&6&9&2&0\\
 $4,1^2$&15&6&3&4&0\\
 $4,2$&15&7&9&4&3\\
 $5,1$&6&10&15&10&0\\
 $6$&1&15&45&20&15\\\hline
 total&203&&&&
\end{tabular}
\end{center}
For example the type $3,2,1$ has $60=6!/(3!2!)$ labelled representatives, atomic size four, one triple and $\binom42-3=3$ disjoint edge pairs. The type $4,2$ contributes $3$ perfect matchings from its four-label block and one from its pair block. These observations account for the table by the same formulas in every row.

\subsection{The optimal approximations}
For this example it is convenient to use the unnormalized inner product $\langle f,g\rangle_*=\sum_P f(P)g(P)=203\langle f,g\rangle$. It has the same projections. All approximants are invariant by uniqueness. The affine basis is $1,s$, the degree-two basis is $1,s,D$, and the rank-two basis is $1,s,D,T$. Accordingly, their normal equations are the successive leading principal systems in the following matrix equation:
\begin{equation}\label{eq:appmatrix}
 \begin{pmatrix}
 203&780&675&300\\
 780&3930&4275&2100\\
 675&4275&6255&2880\\
 300&2100&2880&1600
 \end{pmatrix}
 \begin{pmatrix}a_0\\a_1\\a_2\\a_3\end{pmatrix}
 =\begin{pmatrix}75\\585\\1125\\480\end{pmatrix}.
\end{equation}
For instance $\langle 1,s\rangle_*=780=15B_5$, $\langle1,D\rangle_*=675=45B_4$, and $\langle1,T\rangle_*=300=20B_4$. The other entries are the sums of products of the columns of the table weighted by $o_\lambda$. Alternatively, Proposition~\ref{prop:quadmoment} gives the same moments using $B_2=2,B_3=5,B_4=15,B_5=52,B_6=203$. The squared target norm is
\[
 \|f\|_*^2=15\cdot1^2+15\cdot3^2+1\cdot15^2=375.
\]
The right side of \eqref{eq:appmatrix} also comes from these three nonzero rows: its first component is $15+45+15=75$, its second $45+315+225=585$, its third $45+405+675=1125$, and its last $0+180+300=480$.

Eliminating $a_0$ using the first equation gives
\[
 \begin{pmatrix}
 189390&341325&192300\\
 341325&814140&382140\\
 192300&382140&234800
 \end{pmatrix}
 \begin{pmatrix}a_1\\a_2\\a_3\end{pmatrix}
 =\begin{pmatrix}60255\\177750\\74940\end{pmatrix},
\]
with $a_0=(75-780a_1-675a_2-300a_3)/203$. The affine case uses the first row with $a_2=a_3=0$. Eliminating $a_1$ from the other two rows (multiplying by $189390$ before subtraction and dividing by the common factor $15225$) gives
\begin{equation}\label{eq:appreduced}
 \begin{pmatrix}2475351&442476\\442476&491920\end{pmatrix}
 \begin{pmatrix}a_2\\a_3\end{pmatrix}
 =\begin{pmatrix}860265\\171156\end{pmatrix}.
\end{equation}
For the degree-two approximation, set $a_3=0$ in the first equation to obtain $a_2=95585/275039$. The rank-two approximation solves the full system. Back substitution in each case gives the following coefficients on $1,s,D,T$:
\begin{center}
\begin{tabular}{l|rrrr}
 approximation&$a_0$&$a_1$&$a_2$&$a_3$\\\hline
 affine&$-5385/6313$&$4017/12626$&0&0\\[2pt]
 degree two&$109470/275039$&$-84762/275039$&$95585/275039$&0\\[2pt]
 rank two&$265830/562051$&$-189618/562051$&$191101/562051$&$23664/562051$
\end{tabular}
\end{center}
These fractions can also be verified directly in \eqref{eq:appmatrix}, using only the applicable leading principal equations. To compute the squared errors subtract $a_0\cdot75+a_1\cdot585+a_2\cdot1125+a_3\cdot480$ from $375$, with absent coefficients zero. This follows from \eqref{eq:gram-inverse} with the unnormalized norm. The results are
\begin{center}
\begin{tabular}{l|r}
 approximation&$\|f-g\|_*^2$\\\hline
 constant&$70500/203$\\[2pt]
 affine&$3192555/12626$\\[2pt]
 degree two&$36982020/275039$\\[2pt]
 rank two&$75411060/562051$
\end{tabular}
\end{center}
The constant approximation is $75/203$. The improvement from degree two to rank two is strictly positive even without comparing large fractions: \eqref{eq:appreduced} has a nonzero solution for $a_3$, so the rank-two projection does not lie in the degree-two subspace, and \eqref{eq:pythapprox} gives strict improvement. In the normalized norm all squared errors are divided by $203$.

\subsection{What coincides, and what does not}
Since the target has only matching monomials of size three, both coefficient truncations at order two are the zero polynomial. If we require that the approximating AMLE also have zero redundancy, the two order-two spaces coincide by Theorem~\ref{thm:zero}; their invariant space is $\operatorname{span}\{1,s,D\}$. This is exactly the unrestricted degree-two space within the invariant functions. The common constrained least-squares projection is therefore the degree-two approximation in the coefficient table. In contrast the unrestricted rank-two projection has a positive triple coefficient, namely $23664/562051$. This explicitly proves that zero redundancy of the \emph{target} alone does not force the two unrestricted optimal approximations to coincide. At order three the target already belongs to both unrestricted spaces, so both least-squares errors become zero. The order-two phenomenon is a genuine distinction between the competing notions of approximation, not an obstruction to eventual recovery.

\subsection{The effect on spine curvature}
Write the two orbit-sum AMLEs as
\begin{align*}
 \AMLE_D(q)&=M_2(q),\\
 \AMLE_T(q)&=\sum_{1\le i<j<k\le6}q_{ij}q_{ik}q_{jk}.
\end{align*}
Thus a polynomial with the displayed coefficients has diagonal and triple-count polynomials
\[
 \phi_g(t)=a_0+15a_1t+45a_2t^2+20a_3t^3,\qquad
 \chi_g(t)=20a_3t^3.
\]
The triple term vanishes for the degree-two approximant but not for the rank-two approximant. For the target, $\phi_f(t)=15t^3$ and $\chi_f=0$. In the notation of Section~6, the two Hessian coefficients for an approximant are $v_g=a_3t$ and $w_g=a_2$, while for the target they are $v_f=0$ and $w_f=t$. These follow either by differentiating the orbit sums or by \eqref{eq:v}--\eqref{eq:w}. At a regular point,
\begin{align*}
 \mathcal H_g(t)&=\frac{90a_2+120a_3t}{14\sqrt{15}\,(15a_1+90a_2t+60a_3t^2)},\\
 \mathcal K_g(t)&=\frac{4\sqrt{15}\,(a_2-a_3t)}{15a_1+90a_2t+60a_3t^2},\\
 \mathcal H_f(t)&=\frac{1}{7\sqrt{15}\,t},\qquad
 \mathcal K_f(t)=\frac{4\sqrt{15}}{45t}.
\end{align*}
At $t=1/2$ the two approximants are regular: their diagonal derivatives are $3029895/275039$ and $6110235/562051$, respectively, both positive. Substitution in the formulas above gives their distinct principal-curvature and anisotropy data. In particular the degree-two approximant, like the target, has $\chi=0$, and so obeys the fixed anisotropy-to-mean relation of the matching sector. The rank-two approximant has $\chi\ne0$ at the midpoint and no longer obeys that relation: by \eqref{eq:k1}--\eqref{eq:k2} we have $\kappa_1+3\kappa_2=4\sqrt{15}\,v_g/\phi_g'$, which is nonzero at the midpoint. The vertex-norm improvement thus changes not only the approximation coefficients but also a structural curvature identity. It would be inappropriate to infer a curvature error ordering solely from the ordering of the least-squares errors. The exact curvature formulas and the stability estimate of Proposition~\ref{prop:curvapprox} provide separate means of comparing these quantities.

\subsection{The general perfect-matching family}
The preceding example is entirely hand-verifiable. The following computational extension is descriptive only, and is not used in any proof. For even $n=2\ell$, let
\[
 F_n(q)=\sum_{A\text{ perfect matching of }K_n}q^A.
\]
Its vertex restriction $f_n(P)$ is the number of perfect matchings refining $P$. It vanishes when any block has odd cardinality, and otherwise equals $\prod_{B\in P}(|B|-1)!!$. Indeed every edge of a matching refining $P$ lies inside one block, and a block of size $2j$ has $(2j-1)!!$ perfect matchings, by choosing the partner of a distinguished label and proceeding recursively. The target has a single nonzero orbit of M\"obius coefficients, all equal to one, and its spine polynomial is $(n-1)!!t^\ell$. Its triple polynomial vanishes identically. Both coefficient truncations are therefore zero for $k<\ell$ and exact for $k\ge\ell$. These simple facts explain the choice of family: any nonzero positive-redundancy coefficient of a projection comes from approximation, not from the target.

\subsection{Orbit reduction and exact arithmetic}
For a type $\eta\vdash n$, write $U_\eta(P)=\sum_{Q:\,\operatorname{type}(Q)=\eta}u_Q(P)$, where $u_Q(P)=\mathbf1_{Q\le P}$. This is the vertex restriction of the orbit sum of atomic monomials. Relabelling preserves the uniform vertex norm and each approximation space. Uniqueness of orthogonal projection therefore implies that the optimal approximant of $f_n$ is invariant. For a type $\lambda=(1^{m_1}2^{m_2}\cdots)$ its multiplicity is
\[
 o_\lambda=\frac{n!}{\prod_j(j!)^{m_j}m_j!}.
\]
Consequently the weighted least-squares system on integer partitions is exactly the labelled problem: if $X_{\lambda,\eta}=U_\eta(P_\lambda)$, $W=\operatorname{diag}(o_\lambda)$ and $y_\lambda=f_n(P_\lambda)$, its normal equations are
\[
 (X^\top W X)a=X^\top W y.
\]
The coefficient $a_\eta$ is per labelled partition of type $\eta$, not the coefficient after absorbing its orbit multiplicity. For the degree projection retain types with $s(\eta)\le k$; for the rank projection retain $r(\eta)\le k$; and for the matching projection retain $s(\eta)=r(\eta)\le k$. The two coefficient truncations use the original coefficients instead of solving a normal system. The selected columns are independent by the zeta-basis property.

To compute a matrix entry, temporarily distinguish the nonsingleton blocks of $\eta$ and allocate them successively inside blocks of $\lambda$. A group of size $j$ assigned to a block with $c$ unused labels has $\binom cj$ choices. Replace its capacity by $c-j$ and continue. Equal capacities may be grouped with their multiplicities. At the end divide by $\prod_{j\ge2}m_j(\eta)!$ to remove the ordering of equal-sized groups. The remaining labels form singleton blocks. This counts every refining partition once. The implementation uses memoized integer counts and rational elimination; it does not sample partitions or use floating-point linear algebra.

\subsection{Comparison of the approximation hierarchies}
The illustrative run covers even $n=6,8,\ldots,24$ and $k=0,1,2,3,4$, with five methods at each pair $(n,k)$ (250 approximation records). Define $E_{\rm AD}$ and $E_{\rm LR}$ as the squared vertex errors of the unrestricted projections, using the same uniform measure, and set
\[
 I_{n,k}=1-E_{\rm LR}/E_{\rm AD}\quad(E_{\rm AD}>0).
\]
The normalization by $B_n$ cancels in this ratio. Table~\ref{tab:comp-improve} reports $100I_{n,k}$; orders zero and one coincide because the spaces coincide. A dash means $E_{\rm AD}=0$, so the ratio is undefined.
\begin{table}[htbp]
\centering
\begin{tabular}{r|rrr}
$n$ & $k=2$ & $k=3$ & $k=4$\\\hline
6 & 0.215526 & -- & -- \\
8 & 0.213489 & 0.212594 & -- \\
10 & 0.098704 & 0.400185 & 0.147254 \\
12 & 0.042009 & 0.247006 & 0.489341 \\
14 & 0.017601 & 0.125761 & 0.391492 \\
16 & 0.007225 & 0.061081 & 0.231088 \\
18 & 0.002908 & 0.028475 & 0.127110 \\
20 & 0.001150 & 0.012834 & 0.066009 \\
22 & 0.000448 & 0.005623 & 0.032776 \\
24 & 0.000172 & 0.002404 & 0.015692 \\
\end{tabular}
\caption{Percentage reduction in squared vertex error by the rank projection relative to the degree projection. Rounded display of exact rational data.}\label{tab:comp-improve}
\end{table}

For every tested nonexact degree projection at orders two through four, the rank projection strictly improves the squared vertex error. The relative improvement is small at the largest tested sizes; this finite observation does not establish a limiting law. In particular at $n=24$, $k=4$, the two relative squared errors (divided by $\|f_n\|^2$) are approximately $0.982636$ and $0.982482$, respectively. Thus the improvement should not be confused with accurate approximation of this rapidly growing target. Figure~\ref{fig:comp-improve} displays the same comparison on a logarithmic scale, omitting exact cases.
\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{relative_improvement.png}
\caption{Relative squared-error improvement in the finite matching-family experiment. No extrapolation is asserted.}\label{fig:comp-improve}
\end{figure}

\subsection{Curvature distortion}
For an invariant approximant with orbit coefficients $a_\eta$, form
\[
 \phi_g(t)=\sum_\eta o_\eta a_\eta t^{s(\eta)},\qquad
 \chi_g(t)=\sum_\eta o_\eta a_\eta c_3(\eta)t^{s(\eta)}.
\]
The archive records these polynomials' relevant evaluations, the first two derivatives of $\phi_g$, the Hessian coefficients, and the curvature quantities at $t=1/4,1/2,3/4$. The zero-redundancy identity motivates the normalized defect
\[
 \frac{\Delta_g(t)}{\sqrt N}
 =\frac{\kappa_1(t)+(n-3)\kappa_2(t)}{\sqrt N}
 =\frac{(n-2)v_g(t)}{\phi_g'(t)}.
\]
The last equality follows by adding the two principal-curvature formulas with the indicated multiplicities. The normalization removes the square root and makes the defect rational at rational regular spine points. The principal curvatures, mean curvature and anisotropy are likewise stored divided by $\sqrt N$; bending variance is stored without scaling. When $\phi_g'=0$, regular curvature is undefined and the corresponding data fields are blank. Figure~\ref{fig:comp-defect} illustrates the defect for rank projection; matching-supported projections have identically zero defect wherever regular. The six-label example above explains analytically why the unrestricted rank projection need not preserve this property. No general ordering of curvature errors is inferred from least-squares errors.
\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{matching_curvature_defect.png}
\caption{Normalized matching curvature defect in the computational example. The plotted absolute values concern regular spine intersections only.}\label{fig:comp-defect}
\end{figure}

\subsection{Reproducibility and supplementary material}
The companion archive, \emph{Atomic Multilinear Extensions of Partition Functions: Reproducible Computational Examples of Approximation and Curvature}, version 0.1, contains the Python sources, exact CSV data, parameters, plots, mathematical documentation and a SHA-256 manifest. The entry point is \texttt{src/reproduce\_all.py}; it uses only the Python standard library (Python 3.10 or later). The optional plotting script uses Matplotlib. The separate \texttt{src/check\_small.py} enumerates labelled partitions for $n=4,6$ to compare the orbit counts with the symmetry-reduced computation. The six-label output is compared with the exact fractions in the preceding hand-worked example. These are checks of numerical implementation only. The companion archive is prepared for separate Zenodo deposition; a persistent identifier will be added when assigned. No software or data file is necessary to read or verify the analytical proofs.

\end{document}